\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,calc}
\definecolor{linkblue}{RGB}{0,103,148}
\definecolor{accblue}{RGB}{40,95,125}
\definecolor{accamber}{RGB}{161,107,36}
\definecolor{paleblue}{RGB}{232,241,246}
\definecolor{paleamber}{RGB}{248,240,228}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={The lattice diagram conjectures, regularity of sums and induction for Procesi fibres},pdfauthor={Eren Ercan}}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}
\newcommand{\Ht}{\widetilde H}
\newcommand{\fm}{\mathfrak m}
\newcommand{\bw}{\mathop{\textstyle\bigwedge}\nolimits}
\newcommand{\Ah}{\widehat A}
\newcommand{\res}{\operatorname{res}}
\newcommand{\wt}{\operatorname{wt}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\supp}{Supp}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\rk}{rank}

\newcommand{\Rd}{\mathrm{R}}
\newcommand{\eps}{\varepsilon}

\title[The lattice diagram conjectures]{The lattice diagram conjectures, regularity of sums and induction for Procesi fibres}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{26 December 2026}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\usepackage{tabularx}
\begin{document}
\begin{abstract}
We prove the one-cell lattice diagram conjectures of F.~Bergeron, N.~Bergeron, Garsia, Haiman and Tesler, including the Pieri character, the four-term recursion and the bases conjecture for each hole. We classify the partitions for which one basis works for every hole. Removing a cell with $k$ cells weakly above and to its right, including the removed cell, gives $k$ copies of the regular representation. For a sum of one-hole spaces we determine the full character. The sum is a multiple of the regular representation if and only if the union of the shadows is a translated partition or its half-turn. For general diagrams the regularity conjecture fails. On the three cells $(0,1),(1,0),(1,b)$ the dimension is $36b-26$ and the trace of a three-cycle is $-2$ for every $b\ge2$.

For a planar algebra $A$ of length $n+1$ and $f\in A$ with $\dim fA=s>0$, the image of multiplication in the last slot of the Procesi fibre is induced from the Procesi fibre of $A/\Ann_A(f)$ on $s$ points, restricted to $S_{s-1}$. For every ideal we determine the simultaneous images of all its subideals from its module structure, including intersections for arbitrary families of socle lines. For any number of holes this induction, with both coordinates in every marked slot, holds at every hook and every partition $(a,2,1^b)$. We compute the bigraded characters at hooks. For two removals with Gorenstein image algebra and for any number leaving at most two cells of the shadow the induction holds at every label.
\end{abstract}

\maketitle
\begingroup
\setcounter{tocdepth}{1}\small
\tableofcontents
\endgroup
\clearpage
\begin{table}[!htbp]
\centering
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{11.6cm}@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\
\midrule
One hole&$M_{\mu/ij}\cong\C[S_n]^{\oplus k}$ with $k$ the size of the shadow of $(i,j)$, and $C_{\mu/ij}=\sum_{\rho\to\tau}c_{\tau\rho}\Ht_{\mu-\tau+\rho}$ (Theorem~\ref{thm:A}, Sections~\ref{sec:fibre} and~\ref{sec:characters}).\\[3pt]
All ideals, all functions&$f(x_{n+1},y_{n+1})\,P_{n+1}(I)\cong\C[S_n]^{\oplus r}$ with $r$ the rank of $f$ on $\C[x,y]/I$; over $\C[f]$ the fibre $P_{n+1}(I)$ is $\C[x,y]/I\otimes\C[S_n]$ (Theorem~\ref{thm:B}, Section~\ref{sec:fibre}).\\[3pt]
Induction&The image in the last slot is induced from the Procesi fibre on $A/\Ann_A(f)$, including both coordinates. For socle lines of span $d$ the intersection dimension is $n!/d$ and the sum dimension is $n!\sum_{j=1}^d1/j$ (Section~\ref{sec:induced}).\\[3pt]
Recursion and atoms&The four term recursion; $t^lA^x_{ij}=q^aA^y_{ij}$; every atom is a graded regular representation with an explicit characteristic; $\partial_{p_1}\Ht_\mu=\sum_{(i,j)\in\mu}t^iA^x_{ij}$ (Theorem~\ref{thm:C}, Section~\ref{sec:characters}).\\[3pt]
Bases&$M_{\mu/ij}$ is the direct sum of the spaces $M^T_S(\partial)\Delta_{\mu/i'j'}$ over $D_{ij}(T)$ (Theorem~\ref{thm:D}). Theorem~\ref{thm:common} characterizes the partitions admitting a common basis.\\[3pt]
Exterior powers&For a presentation $G\to\omega_J$ of the canonical module, $\bw^rG/\bw^rK$ has dimension $\binom{m-1}{r-1}\dim\C[x,y]/J$, a perfect pairing, and a monomial basis if $J$ is monomial (Theorems~\ref{thm:dimension} and~\ref{thm:rank}, Section~\ref{sec:exterior}).\\[3pt]
Sums of spaces&Regularity criterion (Theorem~\ref{thm:union}), all bigraded characters \eqref{eq:allunions} and the joint action for arbitrary ideals (Theorem~\ref{thm:family}).\\[3pt]
General diagrams&$\dim M_L=36b-26$ for $L=\{(0,1),(1,0),(1,b)\}$, $b\ge2$, with three-cycle trace $-2$ (Theorem~\ref{thm:E}).\\
Several holes&Induction with the marked coordinates (Theorem~\ref{thm:introind}). All hooks and $(a,2,1^b)$ for every shape and number of holes (Theorems~\ref{thm:allholes} and~\ref{thm:interior}). $\dim M^k_{ij}=n!\binom sk$ for $k=2$ in rectangles, all $k$ in rows, columns, $(a,1)$ and transposes, and $0\le s-k\le2$ in all shadows (Theorems~\ref{thm:multi}, \ref{thm:leave} and~\ref{thm:stretch}).\\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Principal results.}
\label{tab:results}
\end{table}

\section{Introduction}\label{sec:intro}

For a set $L=\{(p_1,q_1),\dots,(p_n,q_n)\}$ of $n$ cells in $\N\times\N$, listed in lexicographic order, put
\begin{equation}\label{eq:DeltaL}
\Delta_L=\frac1{\prod_jp_j!\,q_j!}\,\det\bigl(x_i^{p_j}y_i^{q_j}\bigr)_{i,j=1}^n,\qquad
M_L=\bigl\{w(\partial)\Delta_L: w\in\C[x_1,y_1,\dots,x_n,y_n]\bigr\},
\end{equation}
where $w(\partial)$ is obtained from $w$ by the substitution $x_i\mapsto\partial_{x_i}$, $y_i\mapsto\partial_{y_i}$. The group $S_n$ permutes the pairs $(x_i,y_i)$, and $M_L$ is a bigraded $S_n$-module. Let
\[
C_L(Z;q,t)=\sum_{r,s}t^rq^s\,\operatorname{Frob}(M_L)_{r,s}
\]
be its Frobenius characteristic, where $r$ is the degree in the $x_i$ and $s$ the degree in the $y_i$. We draw partitions in the French way: $\mu$ is the set of cells $(i,j)$ with $0\le j<\mu_{i+1}$, and the cell $(i,j)$ corresponds to the monomial $x^iy^j$. If $L=\mu$ is a partition of $n$, then $M_\mu$ is the Garsia--Haiman module. Haiman proved \cite{Hai01} that $M_\mu$ is isomorphic to the regular representation of $S_n$ and that $C_\mu=\Ht_\mu(Z;q,t)$ is the modified Macdonald polynomial.

Bergeron, Bergeron, Garsia, Haiman and Tesler \cite{BBGHT99} studied the diagrams $\mu/ij$ obtained from a partition $\mu$ of $n+1$ by removing one cell $(i,j)$, the \emph{hole}. The \emph{shadow} of $(i,j)$ is the set of cells $(i',j')$ of $\mu$ with $i'\ge i$ and $j'\ge j$. It is a translate of the diagram of a partition $\tau$. We write $\rho\to\tau$ if $\rho$ arises from $\tau$ by removing a corner. The corners of $\tau$ are corners of $\mu$, and $\mu-\tau+\rho$ denotes $\mu$ with the same corner removed. The Pieri coefficients $c_{\tau\rho}(q,t)$ are defined by
\begin{equation}\label{eq:pieri}
\partial_{p_1}\Ht_\tau=\sum_{\rho\to\tau}c_{\tau\rho}(q,t)\,\Ht_\rho ,
\end{equation}
where $\partial_{p_1}$ is the derivative with respect to the first power sum. They are products of factors $(t^{l}-q^{a+1})/(t^l-q^a)$ and $(q^a-t^{l+1})/(q^a-t^l)$ over the cells in the row and the column of the removed corner \cite{GH95,Mac95}.

\begin{maintheorem}\label{thm:A}
Let $\mu$ be a partition of $n+1$ and $(i,j)\in\mu$. Let $\tau$ be the partition formed by the shadow of $(i,j)$, and let $k=|\tau|$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $M_{\mu/ij}\cong\C[S_n]^{\oplus k}$ as $S_n$-modules. In particular $\dim M_{\mu/ij}=k\,n!$.
\item $\displaystyle C_{\mu/ij}(Z;q,t)=\sum_{\rho\to\tau}c_{\tau\rho}(q,t)\,\Ht_{\mu-\tau+\rho}(Z;q,t).$
\end{enumerate}
\end{maintheorem}

These are Conjectures~I.2 and~I.3 of \cite{BBGHT99}. The right-hand side of (ii) is a combination of Macdonald polynomials with coefficients in $\Q(q,t)$, and the theorem shows that its Schur coefficients are polynomials in $q$ and $t$ with non-negative integer coefficients. For a corner $(i,j)$ both parts are Haiman's theorem for $\mu$ without this corner, and for $(i,j)=(0,0)$ they describe the restriction of $M_\mu$ from $S_{n+1}$ to $S_n$. The conjectures were known for hooks \cite[Section~3]{BBGHT99} and for the part of $y$-degree $0$ \cite{ABB02}, and the inequality $\dim M_{\mu/ij}\le k\,n!$ was proved in \cite[Section~4]{BBGHT99}. Figure~\ref{fig:holes} shows the six modules for the staircase $(3,2,1)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round]
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (0.000,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.270,0.270) {1};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (0.540,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.810,0.270) {5};
\fill[fill={rgb,255:red,128;green,155;blue,171},draw=white,line width=0.35pt] (1.080,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.350,0.270) {14};
\fill[fill={rgb,255:red,105;green,136;blue,156},draw=white,line width=0.35pt] (1.620,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.890,0.270) {24};
\fill[fill={rgb,255:red,122;green,150;blue,167},draw=white,line width=0.35pt] (2.160,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (2.430,0.270) {16};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (0.000,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.270,0.810) {5};
\fill[fill={rgb,255:red,105;green,136;blue,156},draw=white,line width=0.35pt] (0.540,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.810,0.810) {24};
\fill[fill={rgb,255:red,67;green,106;blue,130},draw=white,line width=0.35pt] (1.080,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.350,0.810) {59};
\fill[fill={rgb,255:red,62;green,101;blue,125},draw=white,line width=0.35pt] (1.620,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.890,0.810) {68};
\fill[fill={rgb,255:red,105;green,136;blue,156},draw=white,line width=0.35pt] (2.160,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (2.430,0.810) {24};
\fill[fill={rgb,255:red,128;green,155;blue,171},draw=white,line width=0.35pt] (0.000,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.270,1.350) {14};
\fill[fill={rgb,255:red,67;green,106;blue,130},draw=white,line width=0.35pt] (0.540,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.810,1.350) {59};
\fill[fill={rgb,255:red,48;green,90;blue,116},draw=white,line width=0.35pt] (1.080,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.350,1.350) {94};
\fill[fill={rgb,255:red,67;green,106;blue,130},draw=white,line width=0.35pt] (1.620,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.890,1.350) {59};
\fill[fill={rgb,255:red,128;green,155;blue,171},draw=white,line width=0.35pt] (2.160,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (2.430,1.350) {14};
\fill[fill={rgb,255:red,105;green,136;blue,156},draw=white,line width=0.35pt] (0.000,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.270,1.890) {24};
\fill[fill={rgb,255:red,62;green,101;blue,125},draw=white,line width=0.35pt] (0.540,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.810,1.890) {68};
\fill[fill={rgb,255:red,67;green,106;blue,130},draw=white,line width=0.35pt] (1.080,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.350,1.890) {59};
\fill[fill={rgb,255:red,105;green,136;blue,156},draw=white,line width=0.35pt] (1.620,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.890,1.890) {24};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (2.160,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (2.430,1.890) {5};
\fill[fill={rgb,255:red,122;green,150;blue,167},draw=white,line width=0.35pt] (0.000,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.270,2.430) {16};
\fill[fill={rgb,255:red,105;green,136;blue,156},draw=white,line width=0.35pt] (0.540,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.810,2.430) {24};
\fill[fill={rgb,255:red,128;green,155;blue,171},draw=white,line width=0.35pt] (1.080,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.350,2.430) {14};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (1.620,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (1.890,2.430) {5};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (2.160,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (2.430,2.430) {1};
\node[anchor=south,font=\footnotesize] at (1.350,2.740) {$(0,0)$:\ \ $\mathbf{720}=6\cdot 5!$};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (4.350,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (4.620,0.270) {1};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (4.890,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (5.160,0.270) {5};
\fill[fill={rgb,255:red,131;green,157;blue,173},draw=white,line width=0.35pt] (5.430,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (5.700,0.270) {13};
\fill[fill={rgb,255:red,138;green,163;blue,178},draw=white,line width=0.35pt] (5.970,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (6.240,0.270) {11};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (4.350,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (4.620,0.810) {5};
\fill[fill={rgb,255:red,107;green,138;blue,157},draw=white,line width=0.35pt] (4.890,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (5.160,0.810) {23};
\fill[fill={rgb,255:red,82;green,117;blue,139},draw=white,line width=0.35pt] (5.430,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (5.700,0.810) {42};
\fill[fill={rgb,255:red,113;green,142;blue,161},draw=white,line width=0.35pt] (5.970,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (6.240,0.810) {20};
\fill[fill={rgb,255:red,131;green,157;blue,173},draw=white,line width=0.35pt] (4.350,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (4.620,1.350) {13};
\fill[fill={rgb,255:red,77;green,113;blue,136},draw=white,line width=0.35pt] (4.890,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (5.160,1.350) {47};
\fill[fill={rgb,255:red,77;green,113;blue,136},draw=white,line width=0.35pt] (5.430,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (5.700,1.350) {47};
\fill[fill={rgb,255:red,131;green,157;blue,173},draw=white,line width=0.35pt] (5.970,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (6.240,1.350) {13};
\fill[fill={rgb,255:red,113;green,142;blue,161},draw=white,line width=0.35pt] (4.350,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (4.620,1.890) {20};
\fill[fill={rgb,255:red,82;green,117;blue,139},draw=white,line width=0.35pt] (4.890,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (5.160,1.890) {42};
\fill[fill={rgb,255:red,107;green,138;blue,157},draw=white,line width=0.35pt] (5.430,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (5.700,1.890) {23};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (5.970,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (6.240,1.890) {5};
\fill[fill={rgb,255:red,138;green,163;blue,178},draw=white,line width=0.35pt] (4.350,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (4.620,2.430) {11};
\fill[fill={rgb,255:red,131;green,157;blue,173},draw=white,line width=0.35pt] (4.890,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (5.160,2.430) {13};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (5.430,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (5.700,2.430) {5};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (5.970,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (6.240,2.430) {1};
\node[anchor=south,font=\footnotesize] at (5.430,2.740) {$(0,1)$:\ \ $\mathbf{360}=3\cdot 5!$};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (8.150,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (8.420,0.270) {1};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (8.690,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (8.960,0.270) {4};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (9.230,0.000) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (9.500,0.270) {5};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (8.150,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (8.420,0.810) {4};
\fill[fill={rgb,255:red,125;green,152;blue,169},draw=white,line width=0.35pt] (8.690,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (8.960,0.810) {15};
\fill[fill={rgb,255:red,138;green,163;blue,178},draw=white,line width=0.35pt] (9.230,0.540) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (9.500,0.810) {11};
\fill[fill={rgb,255:red,146;green,170;blue,184},draw=white,line width=0.35pt] (8.150,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (8.420,1.350) {9};
\fill[fill={rgb,255:red,109;green,139;blue,158},draw=white,line width=0.35pt] (8.690,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (8.960,1.350) {22};
\fill[fill={rgb,255:red,146;green,170;blue,184},draw=white,line width=0.35pt] (9.230,1.080) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (9.500,1.350) {9};
\fill[fill={rgb,255:red,138;green,163;blue,178},draw=white,line width=0.35pt] (8.150,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (8.420,1.890) {11};
\fill[fill={rgb,255:red,125;green,152;blue,169},draw=white,line width=0.35pt] (8.690,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (8.960,1.890) {15};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (9.230,1.620) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (9.500,1.890) {4};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (8.150,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (8.420,2.430) {5};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (8.690,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (8.960,2.430) {4};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (9.230,2.160) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (9.500,2.430) {1};
\node[anchor=south,font=\footnotesize] at (8.960,2.740) {$(0,2)$:\ \ $\mathbf{120}=1\cdot 5!$};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (0.000,3.750) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.270,4.020) {1};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (0.540,3.750) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.810,4.020) {5};
\fill[fill={rgb,255:red,131;green,157;blue,173},draw=white,line width=0.35pt] (1.080,3.750) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.350,4.020) {13};
\fill[fill={rgb,255:red,113;green,142;blue,161},draw=white,line width=0.35pt] (1.620,3.750) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.890,4.020) {20};
\fill[fill={rgb,255:red,138;green,163;blue,178},draw=white,line width=0.35pt] (2.160,3.750) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (2.430,4.020) {11};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (0.000,4.290) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.270,4.560) {5};
\fill[fill={rgb,255:red,107;green,138;blue,157},draw=white,line width=0.35pt] (0.540,4.290) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.810,4.560) {23};
\fill[fill={rgb,255:red,77;green,113;blue,136},draw=white,line width=0.35pt] (1.080,4.290) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.350,4.560) {47};
\fill[fill={rgb,255:red,82;green,117;blue,139},draw=white,line width=0.35pt] (1.620,4.290) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.890,4.560) {42};
\fill[fill={rgb,255:red,131;green,157;blue,173},draw=white,line width=0.35pt] (2.160,4.290) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (2.430,4.560) {13};
\fill[fill={rgb,255:red,131;green,157;blue,173},draw=white,line width=0.35pt] (0.000,4.830) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.270,5.100) {13};
\fill[fill={rgb,255:red,82;green,117;blue,139},draw=white,line width=0.35pt] (0.540,4.830) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.810,5.100) {42};
\fill[fill={rgb,255:red,77;green,113;blue,136},draw=white,line width=0.35pt] (1.080,4.830) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.350,5.100) {47};
\fill[fill={rgb,255:red,107;green,138;blue,157},draw=white,line width=0.35pt] (1.620,4.830) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.890,5.100) {23};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (2.160,4.830) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (2.430,5.100) {5};
\fill[fill={rgb,255:red,138;green,163;blue,178},draw=white,line width=0.35pt] (0.000,5.370) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.270,5.640) {11};
\fill[fill={rgb,255:red,113;green,142;blue,161},draw=white,line width=0.35pt] (0.540,5.370) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.810,5.640) {20};
\fill[fill={rgb,255:red,131;green,157;blue,173},draw=white,line width=0.35pt] (1.080,5.370) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.350,5.640) {13};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (1.620,5.370) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (1.890,5.640) {5};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (2.160,5.370) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (2.430,5.640) {1};
\node[anchor=south,font=\footnotesize] at (1.350,5.950) {$(1,0)$:\ \ $\mathbf{360}=3\cdot 5!$};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (4.350,3.750) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (4.620,4.020) {1};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (4.890,3.750) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (5.160,4.020) {4};
\fill[fill={rgb,255:red,146;green,170;blue,184},draw=white,line width=0.35pt] (5.430,3.750) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (5.700,4.020) {9};
\fill[fill={rgb,255:red,163;green,183;blue,196},draw=white,line width=0.35pt] (5.970,3.750) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (6.240,4.020) {6};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (4.350,4.290) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (4.620,4.560) {4};
\fill[fill={rgb,255:red,138;green,163;blue,178},draw=white,line width=0.35pt] (4.890,4.290) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (5.160,4.560) {11};
\fill[fill={rgb,255:red,122;green,150;blue,167},draw=white,line width=0.35pt] (5.430,4.290) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (5.700,4.560) {16};
\fill[fill={rgb,255:red,146;green,170;blue,184},draw=white,line width=0.35pt] (5.970,4.290) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (6.240,4.560) {9};
\fill[fill={rgb,255:red,146;green,170;blue,184},draw=white,line width=0.35pt] (4.350,4.830) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (4.620,5.100) {9};
\fill[fill={rgb,255:red,122;green,150;blue,167},draw=white,line width=0.35pt] (4.890,4.830) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (5.160,5.100) {16};
\fill[fill={rgb,255:red,138;green,163;blue,178},draw=white,line width=0.35pt] (5.430,4.830) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (5.700,5.100) {11};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (5.970,4.830) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (6.240,5.100) {4};
\fill[fill={rgb,255:red,163;green,183;blue,196},draw=white,line width=0.35pt] (4.350,5.370) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (4.620,5.640) {6};
\fill[fill={rgb,255:red,146;green,170;blue,184},draw=white,line width=0.35pt] (4.890,5.370) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (5.160,5.640) {9};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (5.430,5.370) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (5.700,5.640) {4};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (5.970,5.370) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (6.240,5.640) {1};
\node[anchor=south,font=\footnotesize] at (5.430,5.950) {$(1,1)$:\ \ $\mathbf{120}=1\cdot 5!$};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (0.000,6.980) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.270,7.250) {1};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (0.540,6.980) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.810,7.250) {4};
\fill[fill={rgb,255:red,146;green,170;blue,184},draw=white,line width=0.35pt] (1.080,6.980) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (1.350,7.250) {9};
\fill[fill={rgb,255:red,138;green,163;blue,178},draw=white,line width=0.35pt] (1.620,6.980) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (1.890,7.250) {11};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (2.160,6.980) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (2.430,7.250) {5};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (0.000,7.520) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.270,7.790) {4};
\fill[fill={rgb,255:red,125;green,152;blue,169},draw=white,line width=0.35pt] (0.540,7.520) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (0.810,7.790) {15};
\fill[fill={rgb,255:red,109;green,139;blue,158},draw=white,line width=0.35pt] (1.080,7.520) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.350,7.790) {22};
\fill[fill={rgb,255:red,125;green,152;blue,169},draw=white,line width=0.35pt] (1.620,7.520) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=white,inner sep=0] at (1.890,7.790) {15};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (2.160,7.520) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (2.430,7.790) {4};
\fill[fill={rgb,255:red,171;green,189;blue,201},draw=white,line width=0.35pt] (0.000,8.060) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.270,8.330) {5};
\fill[fill={rgb,255:red,138;green,163;blue,178},draw=white,line width=0.35pt] (0.540,8.060) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (0.810,8.330) {11};
\fill[fill={rgb,255:red,146;green,170;blue,184},draw=white,line width=0.35pt] (1.080,8.060) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (1.350,8.330) {9};
\fill[fill={rgb,255:red,180;green,197;blue,208},draw=white,line width=0.35pt] (1.620,8.060) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (1.890,8.330) {4};
\fill[fill={rgb,255:red,238;green,244;blue,248},draw=white,line width=0.35pt] (2.160,8.060) rectangle ++(0.540,0.540);
\node[font=\fontsize{6.2}{6.2}\selectfont,text=black!80,inner sep=0] at (2.430,8.330) {1};
\node[anchor=south,font=\footnotesize] at (1.350,8.640) {$(2,0)$:\ \ $\mathbf{120}=1\cdot 5!$};
\draw[fill=white,draw=accblue,line width=0.6pt] (8.210,6.900) rectangle ++(0.54,0.54);
\draw[fill=paleamber,draw=accblue,line width=0.6pt] (8.750,6.900) rectangle ++(0.54,0.54);
\draw[fill=paleamber,draw=accblue,line width=0.6pt] (9.290,6.900) rectangle ++(0.54,0.54);
\draw[fill=white,draw=accblue,line width=0.6pt] (8.210,7.440) rectangle ++(0.54,0.54);
\draw[fill=paleamber,draw=accblue,line width=0.6pt] (8.750,7.440) rectangle ++(0.54,0.54);
\draw[fill=white,draw=accblue,line width=0.6pt] (8.210,7.980) rectangle ++(0.54,0.54);
\fill[accamber] (9.020,7.170) circle (0.085);
\node[anchor=north,font=\footnotesize,align=center] at (9.020,6.820) {hole $(0,1)$ and its\\shadow, $k=3$};
\draw[-{Latex[length=1.6mm]},black!60,line width=0.5pt] (-0.22,0) -- (-0.22,1.35) node[midway,left,font=\scriptsize,text=black!75,rotate=90,anchor=south] {$x$-degree};
\draw[-{Latex[length=1.6mm]},black!60,line width=0.5pt] (0,-0.22) -- (1.35,-0.22) node[midway,below,font=\scriptsize,text=black!75] {$y$-degree};
\end{tikzpicture}

\caption{The modules $M_{321/ij}$ for $S_5$, one for each hole $(i,j)$ of the staircase $(3,2,1)$. Every square is a bidegree and contains the dimension of this part of the module. The total is $5!$ times the number of cells in the shadow of the hole (Theorem~\ref{thm:A}).}
\label{fig:holes}
\end{figure}

\subsection{All ideals and all functions}
Let $H_N=\Hilb^N(\C^2)$ be the Hilbert scheme of ideals of colength $N$ in $R=\C[x,y]$. For $I\in H_N$ let $P_N(I)$ be the fibre at $I$ of the Procesi bundle. It is a quotient of $\C[x_1,y_1,\dots,x_N,y_N]$, of dimension $N!$. For the monomial ideal $I_\mu$ spanned by the $x^iy^j$ with $(i,j)\notin\mu$, it is the quotient by the ideal of all $w$ with $w(\partial)\Delta_\mu=0$. The hole $(i,j)$ corresponds to multiplication by $x_{n+1}^iy_{n+1}^j$ on $P_{n+1}(I_\mu)$ (Lemma~\ref{lem:holes}), and Theorem~\ref{thm:A}(i) is a special case of the following statement.

\begin{maintheorem}\label{thm:B}
Let $I$ be an ideal of colength $n+1$ in $R=\C[x,y]$, let $f\in R$, and let $r$ be the rank of multiplication by $f$ on $R/I$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $f(x_{n+1},y_{n+1})\,P_{n+1}(I)\cong\C[S_n]^{\oplus r}$ as $S_n$-modules.
\item There is an isomorphism of $S_n$-modules $P_{n+1}(I)\cong R/I\otimes\C[S_n]$ which carries multiplication by $f(x_{n+1},y_{n+1})$ to multiplication by $f$ on $R/I$.
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:induced} determines both coordinate actions on the image in (i). Corollary~\ref{cor:betti} shows that one isomorphism in (ii) works for every $f$ if and only if $R/I$ is Gorenstein. For $I=(x^2,xy,y^2)$ the $R$-module $P_3(I)$ needs three generators, so it is not isomorphic to $(R/I)^{\oplus2}$. Nevertheless every single function acts on $P_{n+1}(I)$ as on $n!$ copies of $R/I$: the Jordan type of $f(x_{n+1},y_{n+1})$ on $P_{n+1}(I)$ is that of $f$ on $R/I$ with every block repeated $n!$ times.

Applied to an arbitrary polynomial $f=\sum_cf_c\,x^{c_1}y^{c_2}$ and a monomial ideal, part (i) covers linear combinations of holes. Let $\eps_c$ be the sign $(-1)^{e}$, where $e$ is the number of cells of $\mu$ that follow $c$ in the lexicographic order.

\begin{corollary}\label{cor:combinations}
Let $\mu$ be a partition of $n+1$, let $f=\sum_cf_cx^{c_1}y^{c_2}$, and put $\Delta_{\mu,f}=\sum_{c\in\mu}\eps_c\,f_c\,\Delta_{\mu/c}$. The space of all partial derivatives of $\Delta_{\mu,f}$ is isomorphic to $\C[S_n]^{\oplus r}$, where $r$ is the rank of $f$ on $R/I_\mu$.
\end{corollary}

\subsection{The four term recursion and the atoms}
Let $l$ and $a$ be the numbers of cells of $\mu$ strictly north and strictly east of $(i,j)$. Put $M_{\mu/i'j'}=0$ if $(i',j')\notin\mu$. By \cite[Proposition~I.3]{BBGHT99} the operators $D_x=\sum_i\partial_{x_i}$ and $D_y=\sum_i\partial_{y_i}$ map $M_{\mu/ij}$ onto $M_{\mu/i+1,j}$ and $M_{\mu/i,j+1}$, and both of these spaces are contained in $M_{\mu/ij}$. Let $K^x_{ij}$ and $K^y_{ij}$ be the kernels of $D_x$ and $D_y$ on $M_{\mu/ij}$. The \emph{atoms} of \cite{BBGHT99} are the quotients
\begin{equation}\label{eq:atoms}
\mathbf A^x_{ij}=K^x_{ij}/K^x_{i,j+1},\qquad \mathbf A^y_{ij}=K^y_{ij}/K^y_{i+1,j},
\end{equation}
with Frobenius characteristics $A^x_{ij}$ and $A^y_{ij}$.

\begin{maintheorem}\label{thm:C}
Let $\mu$ be a partition of $n+1$ and $(i,j)\in\mu$, with $l$ and $a$ as above.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $(t^l-q^a)\,C_{\mu/ij}=(t^l-q^{a+1})\,C_{\mu/i,j+1}+(t^{l+1}-q^a)\,C_{\mu/i+1,j}-(t^{l+1}-q^{a+1})\,C_{\mu/i+1,j+1}.$
\item The $S_n$-modules $\mathbf A^x_{ij}$ and $\mathbf A^y_{ij}$ are isomorphic to $\C[S_n]$, and $t^l\,A^x_{ij}=q^a\,A^y_{ij}$.
\item Let $s_1,\dots,s_m$ be the corners of $\mu$ in the shadow of $(i,j)$, from north-west to south-east, $s_r=(l_r,a_r)$. Put $\xi_r=t^{l_r}q^{a_r}$ and $\eta_r=t^{l_{r+1}}q^{a_r}$. Then
\[
q^{-a}A^x_{ij}=t^{-l}A^y_{ij}=\sum_{b=1}^m\frac{\prod_{r=1}^{m-1}(\xi_b-\eta_r)}{\prod_{r\ne b}(\xi_b-\xi_r)}\;\Ht_{\mu-s_b}.
\]
\item $\displaystyle\partial_{p_1}\Ht_\mu=\sum_{(i,j)\in\mu}t^i\,A^x_{ij}.$
\end{enumerate}
\end{maintheorem}

Part (i) is the four term recursion of \cite{BBGHT99}, and the authors called the identity in (ii) the crucial identity. By (iii) the atom of a cell depends, up to a power of $q$ or $t$, only on the set of corners in its shadow, and the sums on the right are Schur positive. By (iv) the restriction of $M_\mu$ to $S_n$ is a sum of $n+1$ graded regular representations indexed by the cells of $\mu$.

\subsection{Bases}\label{ss:bases}
Let $S$ be the set of corners of $\mu$ in the shadow of $(i,j)$. For $P,Q\in\C[x_1,\dots,y_n]$ let $\langle P,Q\rangle$ be the value of $P(\partial)Q$ at the origin. For a non-empty subset $T\subseteq S$ let $M^T_S$ be the orthogonal complement of
\[
\Bigl(\,\bigcap_{s\in T}M_{\mu-s}\Bigr)\cap\Bigl(\,\sum_{s\in S\smallsetminus T}M_{\mu-s}\Bigr)\quad\text{in}\quad\bigcap_{s\in T}M_{\mu-s}.
\]
Divide the shadow of $(i,j)$ into rectangles by vertical lines to the right of each corner, so that every corner $s$ is the north-east cell of one rectangle. Delete the rectangles of the corners that are not in $T$ and slide the others to the left. The resulting diagram, with south-west cell $(i,j)$, is $D_{ij}(T)$; see Figure~\ref{fig:DT}.

\begin{maintheorem}\label{thm:D}
For every partition $\mu$ of $n+1$ and every $(i,j)\in\mu$,
\[
M_{\mu/ij}=\bigoplus_{\emptyset\ne T\subseteq S}\;\bigoplus_{(i',j')\in D_{ij}(T)}M^T_S(\partial)\,\Delta_{\mu/i'j'},
\]
and $g\mapsto g(\partial)\Delta_{\mu/i'j'}$ is injective on $M^T_S$ for every term of the sum.
\end{maintheorem}

This is Conjecture~2.1 of \cite{BBGHT99}, which extends a conjectural decomposition of Bergeron and Garsia for the cell $(0,0)$ \cite{BG99}. It produces bases of all the spaces $M_{\mu/ij}$ from bases of the spaces $M_S^T$, whose dimensions $n!\,(|T|-1)!\,(|S|-|T|)!/|S|!$ were determined by Guo, Kang, Su and Xiong in their proof of the $n!/k$ conjecture \cite[Corollary~1.1 and Theorem~E]{GKSX26}. Their primitive decomposition concerns the corner spaces. Theorem~\ref{thm:D} specifies which derivatives of all the other determinants to use and proves independence. The identity $t^lA^x_{ij}=q^aA^y_{ij}$ was derived from this decomposition in \cite[Section~2]{BBGHT99}.

\subsection{General lattice diagrams}
Conjecture~I.1 of \cite{BBGHT99} states that $M_L$ is a direct sum of regular representations for every lattice diagram $L$.

\begin{maintheorem}\label{thm:E}
For every $b\ge2$ and $L=\{(0,1),(1,0),(1,b)\}$ one has $\dim M_L=36b-26$, and a $3$-cycle has trace $-2$ on $M_L$. Hence $M_L$ is not a direct sum of regular representations of $S_3$.
\end{maintheorem}

\subsection{Which sums of one-hole spaces are regular?}
Allow the hole to move in a nonempty set $B$ of cells of $\mu$ and put
\[
 \mathcal M(B)=\sum_{c\in B}M_{\mu/c},\qquad
 S=\bigcup_{c\in B}\{\text{cells in the shadow of }c\}.
\]
Moving a hole north or east is differentiation, up to sign. Thus $\mathcal M(B)=\mathcal M(S)$.
The set $S$ is a skew diagram. Write $D(S)$ for the set of pairs $(i,j)\in\N^2$
such that a translate of the $(i+1)$ by $(j+1)$ rectangle fits inside $S$.

\begin{maintheorem}[Sums of one-hole spaces]\label{thm:union}
There is an embedding $\mathcal M(B)\hookrightarrow\C[S_n]^{\oplus |S|}$.
The sign and trivial multiplicities are $|S|$ and $|D(S)|$, respectively.
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\mathcal M(B)$ is a sum of regular representations.
\item $\dim\mathcal M(B)=|S|\,n!$.
\item $S$ is a translate of a partition or of a partition rotated by $180^\circ$.
\end{enumerate}
\end{maintheorem}

For example, the two maximal cells of $(2,1)$ give two copies of the sign representation and one trivial representation in their sum. Deleting the south-west cell from a rectangle leaves a rotated partition. Allowing the hole anywhere in this complement gives one regular representation per remaining cell. Section~\ref{sec:families} gives the bigraded character even when regularity fails, and computes intersections of the spaces in the same coordinates.

\subsection{A common basis for every hole}
Theorem~\ref{thm:D} gives a basis for each hole. Can one choose a single basis of $M_{\mu/00}$ such that each $M_{\mu/c}$ is spanned by a subset? Write the corners $s_i=(u_i,v_i)$ from north-west to south-east, so $u_1>\cdots>u_m$ and $v_1<\cdots<v_m$.

\begin{maintheorem}\label{thm:common}
A common basis exists if and only if $m\le2$, or $m=3$ and
\[
             u_1>u_2+u_3,\qquad v_3>v_1+v_2 .
\]
When it exists one may take a decomposition into homogeneous irreducible $S_n$-modules, with every one-hole space a sum of summands. In every other case three holes already violate distributivity.
\end{maintheorem}

Thus $(3,2,1)$ has a common basis. Repeating the bottom row gives $(3,3,2,1)$, where three holes give a defect of dimension $6720$ in the distributive law (Figure~\ref{fig:lines}).

\subsection{Several marked slots}
For a partition of $N=n+k$, remove any $k$ cells in a fixed shadow of size $s\ge k$ and take the sum of the derivative spaces over all these choices. Bergeron's conjecture is that the dimension is $\binom sk n!$ \cite[Conjecture~3.8]{Ava02}. We compare the action of all the coordinates of the removed points.

\begin{maintheorem}\label{thm:introind}
Let $A$ be any finite planar quotient of length $N$, $f\in A$, $s=\dim fA\ge k$, $D=A/\Ann_A(f)$ and $r=s-k$. Put $z=\prod_{i=n+1}^N f(x_i,y_i)$. Compare the two modules
\[
                    zP_N(A),\qquad
                    \operatorname{Ind}_{S_r}^{S_n}P_s(D)
\]
for $S_n$ and the marked algebra $D^{\otimes k}\rtimes S_k$. On each $S_n$-multiplicity space every matrix of polynomials in the marked coordinates has rank at most its rank on the right.

The multiplicity spaces are isomorphic as marked modules for every hook and every $(a,2,1^b)$. They are isomorphic at all labels if $k=1$, $r\le2$, $D$ is curvilinear, or $k=2$ and $D$ is Gorenstein.
\end{maintheorem}

Theorems~\ref{thm:fixedD}, \ref{thm:interior} and~\ref{thm:fullind} prove these assertions. They also allow different restrictions on the removed points. For instance if $k\ge1$ and $g\in A$, put $t=\dim fgA$. In every case of the comparison at all labels,
\[
          \rk\bigl(g(x_N,y_N)z\mid P_N(A)\bigr)
                   = n!\,t\,(s-1)_{k-1},
\]
where $(s-1)_{k-1}=(s-1)!/(s-k)!$. Indeed on the right of the comparison Theorem~\ref{thm:B} gives rank $t(s-1)!$ before induction. In the diagram problem $f=x^iy^j$ selects the shadow and $g$ can select any smaller shadow for the last point.

\subsection{Method}
Let $H_{n,n+1}$ be the nested Hilbert scheme of pairs $I\subset I'$ of ideals of colength $n+1$ and $n$. The Procesi bundle $P_{n+1}$ is the direct image of the pullback of $P_n$, and $x_{n+1},y_{n+1}$ are the coordinates of the point that is removed from $I$. For $I$ supported at one point, the fibre over $I$ is the projective space of lines $\ell$ in the socle of $R/I$, where $\ell$ corresponds to the ideal $I+\ell$. Guo, Kang, Su and Xiong proved that near this projective space the pullback of $P_n$ is a direct sum of exterior powers of the tautological quotient bundle $Q$ \cite{GKSX26}. We compute the sections of $\bw^pQ$ and the action of $R$ on them. They are the modules
\begin{equation}\label{eq:NrIntro}
N_r(\theta)=\bw^rG/\bw^rK,\qquad 0\to K\to G\xrightarrow{\ \theta\ }\omega_I\to0,\qquad r=\rk G-p,
\end{equation}
attached to a free presentation of the canonical module $\omega_I=\Hom_\C(R/I,\C)$. For $r=1$ this is $\omega_I$, for $r=\rk G$ it is $R/I$, and for two-corner partitions these are the only ones. A function $f$ enters through the ideal $(I:f)$. Composing $\theta$ with the surjection $\omega_I\to\omega_{(I:f)}$ gives a presentation $\theta''$ with the same $G$, and the natural bilinear forms satisfy
\begin{equation}\label{eq:key}
(f\,w,v)_\theta=(w,v)_{\theta''}.
\end{equation}
Both forms are perfect, so the rank of $f$ on $N_r(\theta)$ is $\dim N_r(\theta'')=\binom{\rk G-1}{r-1}\dim R/(I:f)$, a fixed multiple of the rank of $f$ on $R/I$. Geometrically, a hole selects the linear subspace of $\PP(\soc R/I_\mu)$ spanned by the corners in its shadow (Figure~\ref{fig:plane}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round]
\newcommand{\yd}[4]{% x y list color
  \foreach \r/\c in {#3} {\draw[fill=#4,draw=accblue,line width=0.45pt] (#1+\c*0.23,#2+\r*0.23) rectangle ++(0.23,0.23);}}
\coordinate (A) at (2.55,3.75); \coordinate (B) at (4.75,0.55); \coordinate (C) at (0.35,0.55);
\fill[paleblue] (A)--(B)--(C)--cycle;
\draw[accblue,line width=0.7pt] (A)--(C);
\draw[accamber,line width=1.7pt] (A)--(B);
\draw[accamber,line width=1.7pt] (B)--(C);
\foreach \p in {A,B,C} \fill[accblue] (\p) circle (0.075);
\yd{2.20}{3.98}{0/0,0/1,0/2,1/0,1/1}{white}
\yd{5.00}{0.20}{0/0,0/1,0/2,1/0,2/0}{white}
\yd{-0.72}{0.20}{0/0,0/1,1/0,1/1,2/0}{white}
\node[font=\footnotesize,anchor=west] at (2.98,4.2) {$\mu-s_1$};
\node[font=\footnotesize,anchor=north] at (5.35,0.16) {$\mu-s_2$};
\node[font=\footnotesize,anchor=north] at (-0.42,0.16) {$\mu-s_3$};
\node[font=\footnotesize,text=accamber,anchor=west] at (3.78,2.25) {hole $(1,0)$};
\node[font=\footnotesize,text=accamber,anchor=north] at (2.55,0.46) {hole $(0,1)$};
\node[font=\footnotesize,text=accblue] at (2.45,1.6) {hole $(0,0)$};
\begin{scope}[shift={(7.0,0.35)}]
\node[font=\normalsize] (N1) at (0,2.9) {$N_r(\theta)$};
\node[font=\normalsize] (N2) at (4.7,2.9) {$N_r(\theta)$};
\node[font=\normalsize] (N3) at (2.35,1.35) {$N_r(\theta'')$};
\draw[-{Latex[length=2mm]},line width=0.6pt] (N1)--(N2) node[midway,above,font=\small] {$f$};
\draw[-{Latex[length=2mm] Latex[length=2mm]},line width=0.6pt] (N1)--(N3) node[midway,below left,font=\small] {$\res$};
\draw[{Hooks[right,length=1.6mm]}-{Latex[length=2mm]},line width=0.6pt] (N3)--(N2) node[midway,below right,font=\small] {$\res^*$};
\node[font=\small] at (2.35,0.35) {$(f\,w,v)_{\theta}=(\res w,\res v)_{\theta''}$};
\end{scope}
\end{tikzpicture}

\caption{Left: the plane $\PP(\soc R/I_\mu)$ for $\mu=(3,2,1)$. Its torus-fixed points are the three partitions obtained by removing a corner. A hole selects the span of the corners in its shadow: the holes $(1,0)$ and $(0,1)$ select two of the lines, the hole $(0,0)$ the whole plane. Right: multiplication by $f$ on $N_r(\theta)$ factors through $N_r(\theta'')$, and the two maps are adjoint to each other.}
\label{fig:plane}
\end{figure}

\section{The Procesi bundle near a socle fibre}\label{sec:procesi}

Throughout $R=\C[x,y]$, and $n\ge1$ is fixed. For an ideal $I\subset R$ of finite colength and $a\in\supp(R/I)$ let $(R/I)_a$ be the local component of $R/I$ at $a$.

\subsection{The fibres}\label{ss:fibres}
Let $P_N$ be the Procesi bundle on $H_N$. We use the following facts from \cite{Hai01}. The fibre $P_N(I)$ is a quotient of $\C[x_1,y_1,\dots,x_N,y_N]$ by an $S_N$-stable ideal, it affords the regular representation of $S_N$, and for every $g\in R$
\begin{equation}\label{eq:trace}
\sum_{i=1}^Ng(x_i,y_i)\ \text{ acts on $P_N(I)$ as the scalar }\ \Tr(g\,|\,R/I).
\end{equation}
For a partition $\mu$ of $N$ one has
\begin{equation}\label{eq:Pmu}
P_N(I_\mu)=\C[x_1,\dots,y_N]/\{w:w(\partial)\Delta_\mu=0\},
\end{equation}
and its Frobenius characteristic is $\Ht_\mu(Z;q,t)$, where $t$ records the $x$-degree and $q$ the $y$-degree. We write $\cP=\C[x_1,y_1,\dots,x_n,y_n]$.

For a polynomial $\Delta\in\cP$ let $\Ann(\Delta)=\{w\in\cP:w(\partial)\Delta=0\}$. With respect to the form $\langle P,Q\rangle=P(\partial)Q|_0$ the ideal $\Ann(\Delta)$ is the orthogonal complement of the space $M$ of all derivatives of $\Delta$. Hence $M$ is dual to $\cP/\Ann(\Delta)$. The form preserves degrees and representations of $S_n$ are self-dual, so
\begin{equation}\label{eq:dual}
M\cong\cP/\Ann(\Delta)
\end{equation}
as $S_n$-modules if $\Delta$ is alternating, and as bigraded $S_n$-modules if $\Delta$ is moreover bihomogeneous.

\begin{lemma}\label{lem:holes}
Let $\mu$ be a partition of $n+1$ and put $P=P_{n+1}(I_\mu)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The map $\cP\to P$ is surjective. The map $\Phi:P\to\cP$ that sends $g$ to the restriction of $g(\partial)\Delta_\mu$ to $x_{n+1}=y_{n+1}=0$ is injective, and
\[
\Phi\bigl(w\,x_{n+1}^{c_1}y_{n+1}^{c_2}\bigr)=\eps_c\,w(\partial)\Delta_{\mu/c}\qquad(w\in\cP,\ c=(c_1,c_2)\in\mu).
\]
\item Let $f=\sum_cf_cx^{c_1}y^{c_2}$ and let $\Delta_{\mu,f}$ be as in Corollary~\ref{cor:combinations}. The space of all derivatives of $\Delta_{\mu,f}$ is isomorphic to $f(x_{n+1},y_{n+1})P$ as an $S_n$-module.
\item $M_{\mu/ij}$ and $P/\Ann_P(x_{n+1}^iy_{n+1}^j)$ are isomorphic as bigraded $S_n$-modules.
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{eq:trace} the elements $x_{n+1}$ and $y_{n+1}$ of $P$ are equal to $-\sum_{i\le n}x_i$ and $-\sum_{i\le n}y_i$, so $\cP\to P$ is surjective. Since $\sum_{i\le n+1}\partial_{x_i}$ and $\sum_{i\le n+1}\partial_{y_i}$ annihilate $\Delta_\mu$, all derivatives of $\Delta_\mu$ are invariant under simultaneous translation of the $n+1$ points. Such a polynomial is determined by its restriction to $x_{n+1}=y_{n+1}=0$, so $\Phi$ is injective by \eqref{eq:Pmu}. The Laplace expansion of $\Delta_\mu$ along the last row is
\[
\Delta_\mu=\sum_{c\in\mu}\eps_c\,\frac{x_{n+1}^{c_1}y_{n+1}^{c_2}}{c_1!\,c_2!}\,\Delta_{\mu/c},
\]
and this gives the formula in (i). By linearity $\Phi(w\,f(x_{n+1},y_{n+1}))=w(\partial)\Delta_{\mu,f}$ for $w\in\cP$. Hence $\Ann(\Delta_{\mu,f})$ is the kernel of the surjection $\cP\to f(x_{n+1},y_{n+1})P$, $w\mapsto w\,f(x_{n+1},y_{n+1})$, and (ii) follows from \eqref{eq:dual}. For $f=x^iy^j$ this kernel is the preimage of $\Ann_P(x_{n+1}^iy_{n+1}^j)$, and (iii) follows from \eqref{eq:dual} as well.
\end{proof}

\subsection{The nested Hilbert scheme}\label{ss:nested}
Let $F_{n+1}=\{(I,a):a\in\supp(R/I)\}\subset H_{n+1}\times\C^2$ be the universal family, and let
\[
H_n\xleftarrow{\ \sigma\ }H_{n,n+1}\xrightarrow{\ \alpha\ }F_{n+1},\qquad
\sigma(I\subset I')=I',\quad \alpha(I\subset I')=\bigl(I,\supp(I'/I)\bigr).
\]
The sheaf $E=\sigma^*P_n$ is an $S_n$-equivariant vector bundle on $H_{n,n+1}$ whose fibres are regular representations. The higher direct images $\Rd^i\alpha_*E$, $i>0$, vanish, the direct image of $\alpha_*E$ on $H_{n+1}$ is $P_{n+1}$, and
\begin{equation}\label{eq:Raction}
g\in R\subset\OO(H_{n+1}\times\C^2)\ \text{ acts on }P_{n+1}\text{ through }F_{n+1}\text{ as }g(x_{n+1},y_{n+1})
\end{equation}
\cite[Section~3.8]{Hai01}, \cite[Corollary~4.5]{GKSX26}.

Fix $I\in H_{n+1}$ and let $\Ah$ be the completed local ring of $H_{n+1}$ at $I$. Since $F_{n+1}$ is finite and flat over $H_{n+1}$, the scheme $F_{n+1}\times_{H_{n+1}}\Spec\Ah$ is the disjoint union of the spectra of complete local rings $\OO_a$, $a\in\supp(R/I)$. Let $S_a$ be the completion of $\Ah\otimes R$ at $(I,a)$, so that $\OO_a$ is a quotient of $S_a$, and put
\[
\omega_a=\Hom_{\Ah}(\OO_a,\Ah),\qquad m_a=\dim\soc(R/I)_a .
\]
Here $m_a$ is the minimal number of generators of $\omega_a$. Choose a surjection $\theta_a:G_a\to\omega_a$ from a free $S_a$-module of rank $m_a$ and let $K_a$ be its kernel. By \cite{ES98} and \cite[Section~2.3]{GKSX26}, the module $K_a$ is generated by $m_a+1$ elements, and
\begin{equation}\label{eq:Ya}
Y_a:=H_{n,n+1}\times_{F_{n+1}}\Spec\OO_a\subset\PP(G_a)=\Proj\Sym G_a
\end{equation}
is the zero scheme of the regular sequence of $m_a+1$ sections of $\OO(1)$ given by these elements. The closed fibre of $Y_a$ is the projective space $Z_a\cong\PP^{m_a-1}$ of lines $\ell\subset\soc(R/I)_a$, and $\sigma(\ell)=I+\ell$. Let $Q$ be the tautological quotient bundle on $\PP(G_a)$, given by
\begin{equation}\label{eq:Q}
0\to\OO(-1)\to G_a^\vee\otimes\OO\to Q\to0,\qquad G_a^\vee=\Hom_{S_a}(G_a,S_a).
\end{equation}
At a point $\ell\in Z_a$ its fibre is $\soc(R/I)_a/\ell$.

\begin{theorem}[{Guo, Kang, Su, Xiong \cite[Theorem~B]{GKSX26}}]\label{thm:GKSX}
The restriction of $E$ to $Y_a$ is a direct summand of a direct sum of bundles $\bw^pQ$ with $0\le p<m_a$.
\end{theorem}

\begin{corollary}\label{cor:splitting}
There are finite-dimensional $S_n$-modules $U_{a,p}$, $0\le p<m_a$, and an $S_n$-equivariant isomorphism
\[
E|_{Y_a}\cong\bigoplus_{p=0}^{m_a-1}\bw^pQ\otimes U_{a,p},\qquad\text{and}\qquad
\bigoplus_{p=0}^{m_a-1}\bw^p(\C^{m_a-1})\otimes U_{a,p}\cong\C[S_n].
\]
If $I=I_\mu$ is monomial, then the $U_{0,p}$ can be bigraded so that the first isomorphism is equivariant for the action of $(\C^*)^2$.
\end{corollary}

\begin{proof}
The bundles $\bw^pQ|_{Z_a}$, $0\le p<m_a$, are pairwise non-isomorphic, and their endomorphism rings are $\C$. An endomorphism of $\bw^pQ$ on $Y_a$ that restricts to an isomorphism on $Z_a$ is an isomorphism, because $Y_a$ is proper over a local scheme with closed fibre $Z_a$. Hence $\End_{Y_a}(\bw^pQ)$ is a local ring with residue field $\C$. The group $S_n$ acts trivially on $Y_a$, so $E|_{Y_a}=\bigoplus_VV\otimes E_V$ with $E_V=\Hom_{S_n}(V,E|_{Y_a})$, where $V$ runs over the irreducible representations. Each $E_V$ is a direct summand of $E|_{Y_a}$. By Theorem~\ref{thm:GKSX} and the Krull--Schmidt theorem $E_V\cong\bigoplus_p\bw^pQ\otimes U_{a,p,V}$ with vector spaces $U_{a,p,V}$, and $U_{a,p}=\bigoplus_VV\otimes U_{a,p,V}$ satisfies the first claim. The second isomorphism is the first one at a point of $Z_a$, since the fibres of $E$ are regular representations.

Suppose that $I=I_\mu$. The torus acts on $Y_0$, on $Q$ and on $E_V$. The space $U_{0,p,V}$ can be defined intrinsically as the quotient of $\Hom_{Y_0}(\bw^pQ,E_V)$ by the subspace of all $\varphi$ such that $\psi\varphi$ is not invertible for any $\psi:E_V\to\bw^pQ$. It carries an action of the torus, its weight vectors lift to weight vectors in $\Hom_{Y_0}(\bw^pQ,E_V)$, and the resulting equivariant map $\bigoplus_p\bw^pQ\otimes U_{0,p,V}\to E_V$ is an isomorphism, since it is one modulo the radical.
\end{proof}

\section{Exterior powers of a presentation of the canonical module}\label{sec:exterior}

This section contains the algebra behind Theorems~\ref{thm:A}--\ref{thm:D}. It is independent of Section~\ref{sec:procesi}.

\subsection{The modules \texorpdfstring{$N_r(\theta)$}{Nr} and their pairing}\label{ss:Nr}
Let $J\subset R$ be an ideal of finite colength $k$. Its canonical module is
\[
\omega_J=\Hom_\C(R/J,\C),\qquad (g\lambda)(b)=\lambda(gb)\quad(g\in R).
\]
Let $\theta:G\to\omega_J$ be a surjection from a free $R$-module $G$ of rank $m$, with kernel $K$. For $r\ge1$ put
\begin{equation}\label{eq:Nr}
N_r(\theta)=\bw^rG\big/\bw^rK ,
\end{equation}
where $\bw^rK$ also denotes the image of $\bw^rK\to\bw^rG$. Then $N_1(\theta)=\omega_J$, and $N_m(\theta)\cong R/J$ by the Hilbert--Burch theorem. We put $N_0(\theta)=0$. If $G=G_1\oplus G_0$ and $\theta=\theta_1\oplus0$, then $K=K_1\oplus G_0$ and
\begin{equation}\label{eq:stabilize}
N_r(\theta)=\bigoplus_{j\ge0}\bw^jG_0\otimes_RN_{r-j}(\theta_1).
\end{equation}
The module $N_r(\theta)$ is supported on $\supp(R/J)$. Two surjections from free modules of the same rank onto a module over a local ring differ by an automorphism. Hence $\dim N_r(\theta)$ depends only on $J$, $m$ and $r$.

Fix a generator of $\bw^mG$. For $r+r'=m+1$ let $\iota:\bw^{r'}G\to\bw^{r'-1}G\otimes_R\omega_J$ be the contraction with $\theta$,
\[
\iota(g_1\wedge\dots\wedge g_{r'})=\sum_i(-1)^{i-1}g_1\wedge\dots\widehat{g_i}\dots\wedge g_{r'}\otimes\theta(g_i),
\]
and define
\begin{equation}\label{eq:pairing}
\langle w,v\rangle_\theta=w\wedge\iota(v)\in\bw^mG\otimes_R\omega_J=\omega_J,\qquad
(w,v)_\theta=\langle w,v\rangle_\theta(1)\in\C
\end{equation}
for $w\in\bw^rG$ and $v\in\bw^{r'}G$.

\begin{lemma}\label{lem:pairing}
The form $(\ ,\ )_\theta$ induces a bilinear pairing $N_r(\theta)\times N_{r'}(\theta)\to\C$, and $(gw,v)_\theta=(w,gv)_\theta$ for $g\in R$.
\end{lemma}

\begin{proof}
If $v\in\bw^{r'}K$, then $\iota(v)=0$. If $w\in\bw^rK$, then $\iota(w)=0$, and since $w\wedge v\in\bw^{m+1}G=0$,
\[
0=\iota(w\wedge v)=\iota(w)\wedge v+(-1)^r\,w\wedge\iota(v)=(-1)^r\,w\wedge\iota(v).\qedhere
\]
\end{proof}

\subsection{Monomial ideals}\label{ss:monomial}
Let $\tau$ be a partition of $k$ with corners
\[
s_r=(l_r,a_r),\quad 1\le r\le m,\qquad l_1>\dots>l_m,\quad a_1<\dots<a_m,
\]
and widths $w_1=a_1+1$, $w_r=a_r-a_{r-1}$ for $r>1$. For $c=(c_1,c_2)$ write $p^c=x^{c_1}y^{c_2}$. The functionals $\delta_c$, $c\in\tau$, dual to the monomials $p^c$, form a basis of $\omega_{I_\tau}$. Let $G=\bigoplus_rRe_r$ and
\begin{equation}\label{eq:thetatau}
\theta_\tau:G\to\omega_{I_\tau},\qquad\theta_\tau(e_r)=\delta_{s_r}.
\end{equation}
For $T=\{t_1<\dots<t_r\}\subseteq\{1,\dots,m\}$ put $e_T=e_{t_1}\wedge\dots\wedge e_{t_r}$ and
\begin{equation}\label{eq:DT}
D(T)=\bigl\{(b_1,b_2):\ w_{t_1}+\dots+w_{t_{q-1}}\le b_2<w_{t_1}+\dots+w_{t_q},\ 0\le b_1\le l_{t_q}\ \text{for some }q\bigr\}.
\end{equation}
The rectangle with $w_t$ columns and $l_t+1$ rows belongs to the corner $s_t$. The diagram $D(T)$ consists of the rectangles of the corners in $T$, moved to the left without gaps, and $D(\{1,\dots,m\})=\tau$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round]
\draw[fill=accblue!62,draw=white,line width=0.5pt] (0.000,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (0.400,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (0.000,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (0.400,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (0.000,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (0.400,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (0.000,1.200) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (0.400,1.200) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (0.000,1.600) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (0.400,1.600) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (0.800,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (1.200,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (1.600,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (0.800,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (1.200,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (1.600,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (0.800,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (1.200,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (1.600,0.800) rectangle ++(0.40,0.40);
\draw[fill=accamber!42,draw=white,line width=0.5pt] (2.000,0.000) rectangle ++(0.40,0.40);
\draw[fill=accamber!42,draw=white,line width=0.5pt] (2.400,0.000) rectangle ++(0.40,0.40);
\node[anchor=north,font=\footnotesize] at (1.400,-0.060) {$\tau=D(\{1,2,3\})$};
\node[font=\scriptsize,text=white] at (0.600,1.800) {$s_1$};
\node[font=\scriptsize,text=black] at (1.800,1.000) {$s_2$};
\node[font=\scriptsize,text=black] at (2.600,0.200) {$s_3$};
\draw[fill=accblue!62,draw=white,line width=0.5pt] (4.000,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (4.400,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (4.000,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (4.400,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (4.000,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (4.400,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (4.000,1.200) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (4.400,1.200) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (4.000,1.600) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (4.400,1.600) rectangle ++(0.40,0.40);
\draw[fill=accamber!42,draw=white,line width=0.5pt] (4.800,0.000) rectangle ++(0.40,0.40);
\draw[fill=accamber!42,draw=white,line width=0.5pt] (5.200,0.000) rectangle ++(0.40,0.40);
\node[anchor=north,font=\footnotesize] at (4.800,-0.060) {$D(\{1,3\})$};
\draw[fill=accblue!30,draw=white,line width=0.5pt] (6.750,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (7.150,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (7.550,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (6.750,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (7.150,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (7.550,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (6.750,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (7.150,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (7.550,0.800) rectangle ++(0.40,0.40);
\draw[fill=accamber!42,draw=white,line width=0.5pt] (7.950,0.000) rectangle ++(0.40,0.40);
\draw[fill=accamber!42,draw=white,line width=0.5pt] (8.350,0.000) rectangle ++(0.40,0.40);
\node[anchor=north,font=\footnotesize] at (7.750,-0.060) {$D(\{2,3\})$};
\draw[fill=accblue!62,draw=white,line width=0.5pt] (9.900,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (10.300,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (9.900,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (10.300,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (9.900,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (10.300,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (9.900,1.200) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (10.300,1.200) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (9.900,1.600) rectangle ++(0.40,0.40);
\draw[fill=accblue!62,draw=white,line width=0.5pt] (10.300,1.600) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (10.700,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (11.100,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (11.500,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (10.700,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (11.100,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (11.500,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (10.700,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (11.100,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (11.500,0.800) rectangle ++(0.40,0.40);
\node[anchor=north,font=\footnotesize] at (10.900,-0.060) {$D(\{1,2\})$};
\draw[fill=accblue!30,draw=white,line width=0.5pt] (13.050,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (13.450,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (13.850,0.000) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (13.050,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (13.450,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (13.850,0.400) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (13.050,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (13.450,0.800) rectangle ++(0.40,0.40);
\draw[fill=accblue!30,draw=white,line width=0.5pt] (13.850,0.800) rectangle ++(0.40,0.40);
\node[anchor=north,font=\footnotesize] at (13.650,-0.060) {$D(\{2\})$};
\end{tikzpicture}

\caption{The partition $\tau=(7,5,5,2,2)$ with its three corners and their rectangles, and the diagrams $D(T)$ for some sets $T$ of corners. The elements $x^{b_1}y^{b_2}e_T$ with $|T|=r$ and $(b_1,b_2)\in D(T)$ form a basis of $N_r(\theta_\tau)$ (Corollary~\ref{cor:basis}).}
\label{fig:DT}
\end{figure}

\begin{lemma}\label{lem:straightening}
Let $|T|=r$ and $c\notin D(T)$. In $N_r(\theta_\tau)$ the element $p^ce_T$ is a linear combination of elements $p^{c'}e_{T'}$ with $c'_1>c_1$ and $c'_2<c_2$. Consequently the elements $p^ce_T$ with $|T|=r$ and $c\in D(T)$ span $N_r(\theta_\tau)$, and $\dim N_r(\theta_\tau)\le\binom{m-1}{r-1}k$.
\end{lemma}

\begin{proof}
Put $e_0=0$. For $1\le t\le m$ and for $1\le t<t'\le m$ the elements
\[
\kappa_t=y^{w_t}e_t-x^{l_{t-1}-l_t}e_{t-1},\qquad
\kappa_{t,t'}=x^{l_t-l_{t'}}e_t-y^{a_{t'}-a_t}e_{t'},\qquad
\kappa_{t,\infty}=x^{l_t+1}e_t
\]
lie in $K$: in the first two cases both terms are mapped to the functional of the same cell, or to zero if $t=1$ in the first case. In $\kappa_1$ the second term is omitted.

Let $T=\{t_1<\dots<t_r\}$ and let $q\in\{1,\dots,r+1\}$ be such that $w_{t_1}+\dots+w_{t_{q-1}}\le c_2$ and, if $q\le r$, $c_2<w_{t_1}+\dots+w_{t_q}$. Since $c\notin D(T)$, we have $c_1\ge l_{t_q}+1$ if $q\le r$. Consider the element
\[
\kappa_{t_1}\wedge\dots\wedge\kappa_{t_{q-1}}\wedge\bigl(\kappa_{t_q,t_{q+1}}\wedge\dots\wedge\kappa_{t_{r-1},t_r}\wedge\kappa_{t_r,\infty}\bigr)\in\bw^rK .
\]
In the bracket a product of terms is non-zero only if the vectors $e_t$ are distinct. The last factor contains only $e_{t_r}$, so the factor before it contributes $e_{t_{r-1}}$, and so on. The bracket is therefore equal to $x^{l_{t_q}+1}e_{t_q}\wedge\dots\wedge e_{t_r}$. In the product of the first $q-1$ factors, the term $y^{w_{t_1}+\dots+w_{t_{q-1}}}e_{t_1}\wedge\dots\wedge e_{t_{q-1}}$ arises from the first summands, and every other term has a larger exponent of $x$ and a smaller exponent of $y$. Hence
\[
x^{l_{t_q}+1}\,y^{w_{t_1}+\dots+w_{t_{q-1}}}\,e_T\equiv\sum\pm\,p^{c'}e_{T'}\pmod{\bw^rK}
\]
with $c'_1>l_{t_q}+1$ and $c_2'<w_{t_1}+\dots+w_{t_{q-1}}$, where $x^{l_{t_q}+1}$ is omitted if $q=r+1$. Multiplication by a monomial gives the first claim. As the exponent of $y$ decreases, repeated application expresses every $p^ce_T$ in the stated spanning set. Its cardinality is
\[
\sum_{|T|=r}\sum_{t\in T}w_t(l_t+1)=\binom{m-1}{r-1}\sum_{t=1}^mw_t(l_t+1)=\binom{m-1}{r-1}k.\qedhere
\]
\end{proof}

\subsection{Dimension and duality}

\begin{theorem}\label{thm:dimension}
Let $J\subset R$ be an ideal of colength $k$ and let $\theta:G\to\omega_J$ be a surjection from a free $R$-module of rank $m$. For $1\le r\le m$,
\[
\dim N_r(\theta)=\binom{m-1}{r-1}\,k ,
\]
and the pairing $N_r(\theta)\times N_{m+1-r}(\theta)\to\C$ is perfect.
\end{theorem}

\begin{proof}
\emph{Families.} Let $\Spec A$ be an affine open neighbourhood of $J$ in $H_k$, let $B_A$ be the algebra of the universal family over it, and let $\omega_A=\Hom_A(B_A,A)$. After shrinking $\Spec A$ we can lift $\theta$ to a surjection $\theta_A:G_A=A[x,y]^m\to\omega_A$. Its kernel $K_A$ is flat over $A$ and commutes with base change, because $\omega_A$ is locally free over $A$. The $A[x,y]$-module $N_r(\theta_A)=\bw^rG_A/\bw^rK_A$ is supported on the universal family, so it is finite over $A$, and $N_r(\theta_A)\otimes_Ak(J')=N_r(\theta_{J'})$ for all $J'\in\Spec A$. In particular $\dim N_r(\theta_{J'})$ is upper semicontinuous in $J'$.

\emph{Lower bound.} Suppose that $\omega_{J'}$ is generated by one element at every point. This holds if $R/J'$ is a product of rings $\C$ and $\C[\eps]/(\eps^2)$. Locally there is a basis $e_1,\dots,e_m$ of $G$ such that $\lambda=\theta(e_1)$ generates $\omega_{J'}$ and $\theta(e_i)=0$ for $i>1$. Then $K=J'e_1\oplus G'$ with $G'=\bigoplus_{i>1}Re_i$, and
\begin{equation}\label{eq:cyclic}
N_r(\theta)=e_1\wedge\bw^{r-1}(\C^{m-1})\otimes R/J',\qquad
(b\,e_1\wedge u,\;b'\,e_1\wedge u')_\theta=\pm\lambda(bb')\,[e_1\wedge u\wedge u'].
\end{equation}
Its dimension is $\binom{m-1}{r-1}k$. Reduced ideals are dense in $H_k$, so $\dim N_r(\theta)\ge\binom{m-1}{r-1}k$ for every $J$.

\emph{Upper bound.} By \eqref{eq:stabilize}, Lemma~\ref{lem:straightening} and Vandermonde's identity the upper bound holds for monomial ideals $I_\tau$ and every $m$ that is at least the number of corners of $\tau$. Let $J$ be arbitrary and suppose first that $m\ge k$, so that $\omega_{J'}$ is a quotient of $R^m$ for all $J'\in H_k$. The closure of the orbit of $J$ under the torus $(\C^*)^2$ contains a monomial ideal, and the torus acts by automorphisms of $R$. Semicontinuity gives the upper bound for $J$. For $m<k$ we apply the case already treated to $\theta\oplus0:G\oplus R^k\to\omega_J$. By \eqref{eq:stabilize}
\[
\sum_{j\ge0}\binom kj\dim N_{r-j}(\theta)=\binom{m+k-1}{r-1}k=\sum_{j\ge0}\binom kj\binom{m-1}{r-j-1}k ,
\]
and induction on $r$ gives $\dim N_r(\theta)=\binom{m-1}{r-1}k$.

\emph{Duality.} By the first part $N_r(\theta_A)$ and $N_{m+1-r}(\theta_A)$ are finite $A$-modules whose fibres have constant dimension, hence locally free of the same rank. The pairing \eqref{eq:pairing} is defined over $A$, with values in $A$, and after shrinking $\Spec A$ its determinant is a function $\delta\in A$. By \eqref{eq:cyclic} the function $\delta$ does not vanish at $J'$ if $R/J'$ is a product of rings $\C$ and at most one ring $\C[\eps]/(\eps^2)$. The ideals supported at $s$ points form a subset of dimension $k+s$ of $H_k$ \cite{Bri77}, so the complement of the set of these $J'$ has codimension two. The zero set of $\delta$ is empty or of codimension one, so $\delta$ is a unit.
\end{proof}

\begin{corollary}\label{cor:basis}
The elements $p^ce_T$ with $|T|=r$ and $c\in D(T)$ form a basis of $N_r(\theta_\tau)$.
\end{corollary}

\subsection{The rank of a function}

\begin{theorem}\label{thm:rank}
Let $\theta:G\to\omega_J$ be as in Theorem~\ref{thm:dimension}, let $f\in R$, and put $J''=(J:f)$. The map
\[
\rho:\omega_J\to\omega_{J''},\qquad\rho(\lambda)(b)=\lambda(fb),
\]
is surjective. Let $\theta''=\rho\,\theta:G\to\omega_{J''}$. The identity of $\bw^rG$ induces a surjection $\res:N_r(\theta)\to N_r(\theta'')$, and
\begin{equation}\label{eq:adjoint}
(f\,w,v)_\theta=(\res w,\res v)_{\theta''}\qquad\bigl(w\in N_r(\theta),\ v\in N_{m+1-r}(\theta)\bigr).
\end{equation}
Consequently $f\,N_r(\theta)\cong N_r(\theta'')$, and the rank of $f$ on $N_r(\theta)$ is $\binom{m-1}{r-1}$ times the rank of $f$ on $R/J$.
\end{theorem}

\begin{proof}
Multiplication by $f$ is an injection $R/J''\to R/J$ with image $f\cdot R/J$. Its transpose $\rho$ is surjective, and $\dim R/J''$ is the rank of $f$ on $R/J$. Since $\ker\theta\subseteq\ker\theta''$, the map $\res$ is defined and surjective. The contractions satisfy $\iota''=(1\otimes\rho)\iota$, so $\langle w,v\rangle_{\theta''}=\rho(\langle w,v\rangle_\theta)$. With $\lambda=\langle w,v\rangle_\theta$ we obtain
\[
(w,v)_{\theta''}=\rho(\lambda)(1)=\lambda(f)=(f\lambda)(1)=(f\,w,v)_\theta .
\]
Both pairings are perfect by Theorem~\ref{thm:dimension}, and $\res$ is surjective in both arguments. Hence $f\,w=0$ if and only if $\res w=0$, so $f\,N_r(\theta)\cong N_r(\theta)/\ker(\res)=N_r(\theta'')$, and the dimension of this module is $\binom{m-1}{r-1}\dim R/J''$.
\end{proof}

\section{The fibre as a module over the last point}\label{sec:fibre}

We determine $P_{n+1}(I)$ as a module over $R\otimes\C[S_n]$, where $g\in R$ acts by $g(x_{n+1},y_{n+1})$. Keep the notation of Section~\ref{ss:nested}, and define $N_r(\theta_a)=\bw^rG_a/\bw^rK_a$ over the ring $S_a$. Let $\theta_{I,a}:G_a\otimes\C\to\omega_a\otimes_{\Ah}\C$ be the reduction of $\theta_a$ modulo the maximal ideal of $\Ah$. It is a minimal presentation of the canonical module of $(R/I)_a$.

\begin{proposition}\label{prop:sections}
For $1\le r\le m_a$ there is an isomorphism of $\OO_a$-modules
\[
N_r(\theta_a)\cong H^0(Y_a,\bw^{m_a-r}Q),
\]
and $H^0(Y_a,\bw^{m_a-r}Q)\otimes_{\Ah}\C\cong N_r(\theta_{I,a})$.
\end{proposition}

\begin{proof}
Write $m=m_a$ and $\PP=\PP(G_a)$. The dual of \eqref{eq:Q} is $0\to Q^\vee\to G_a\otimes\OO\to\OO(1)\to0$. Contraction with $G_a\otimes\OO\to\OO(1)$ gives exact sequences
\begin{equation}\label{eq:contraction}
0\to\bw^rQ^\vee\to\bw^rG_a\otimes\OO\to\bw^{r-1}Q^\vee\otimes\OO(1)\to0,
\qquad \bw^{r-1}Q^\vee\otimes\OO(1)\cong\bw^{m-r}Q,
\end{equation}
where the isomorphism uses $\det Q\cong\OO(1)$. A section of $G_a\otimes\OO$ that comes from $K_a$ vanishes in $\OO_{Y_a}(1)$, so on $Y_a$ it is a section of $Q^\vee$. Hence $\bw^rK_a$ maps to $\bw^rQ^\vee|_{Y_a}$, and \eqref{eq:contraction} induces a map
\begin{equation}\label{eq:NtoH}
N_r(\theta_a)\to H^0(Y_a,\bw^{m-r}Q).
\end{equation}
It is surjective: we have $H^0(\PP,\bw^{m-r}Q)=\bw^rG_a$ by \eqref{eq:contraction}, and the restriction to $Y_a$ is surjective by the Koszul resolution of $\OO_{Y_a}$, since $H^j(\PP^{m-1},\bw^{m-r}Q(-j))=0$ for $j\ge1$ by Bott's theorem.

The module $N_r(\theta_a)$ is free over $\Ah$. Indeed, let $\theta_A:A[x,y]^M\to\omega_A$ be a surjection over a neighbourhood of $I$ in $H_{n+1}$ as in the proof of Theorem~\ref{thm:dimension}. Then $N_r(\theta_A)$ is locally free over $A$ for all $r$, and $N_r(\theta_A)\otimes_A\Ah$ is the direct sum over $a\in\supp(R/I)$ of modules in which $N_r(\theta_a)$ is a direct summand by \eqref{eq:stabilize}. Its rank is $\binom{m-1}{r-1}\dim(R/I)_a$. Over the generic point of $\Spec\Ah$ the map $\alpha$ is an isomorphism, so the right-hand side of \eqref{eq:NtoH} has the same rank. The kernel of the surjection \eqref{eq:NtoH} is therefore a torsion submodule of a free module, and it vanishes. The last claim follows because the formation of $N_r$ commutes with base change.
\end{proof}

\begin{theorem}\label{thm:structure}
Let $I\in H_{n+1}$, and let $U_{a,p}$ be the $S_n$-modules of Corollary~\ref{cor:splitting}. There is an isomorphism of $R\otimes\C[S_n]$-modules
\[
P_{n+1}(I)\cong\bigoplus_{a\in\supp(R/I)}\ \bigoplus_{p=0}^{m_a-1}N_{m_a-p}(\theta_{I,a})\otimes U_{a,p}.
\]
\end{theorem}

\begin{proof}
By Section~\ref{ss:nested} we have $P_{n+1}\otimes\Ah=\bigoplus_aH^0(Y_a,E)$, with $R$ acting through $\OO_a$. Insert Corollary~\ref{cor:splitting} and Proposition~\ref{prop:sections} and reduce modulo the maximal ideal of $\Ah$.
\end{proof}

For example, let $\mu$ be a partition with two corners. Only the modules $N_2=R/I_\mu$ and $N_1=\omega_{I_\mu}$ occur. We have $\dim U_{0,0}=\dim U_{0,1}=n!/2$ by \cite[Corollary~1.1]{GKSX26}, so $P_{n+1}(I_\mu)$ is the direct sum of $n!/2$ copies of $R/I_\mu$ and $n!/2$ copies of $\omega_{I_\mu}$ as an $R$-module. For three corners the module $N_2(\theta_\mu)$ occurs as well.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $r_a$ be the rank of $f$ on $(R/I)_a$, so that $r=\sum_ar_a$. By Theorem~\ref{thm:rank}, applied to the ideal $J$ with $R/J=(R/I)_a$, the rank of $f$ on $N_{m_a-p}(\theta_{I,a})$ is $\binom{m_a-1}{p}r_a$. By Theorem~\ref{thm:structure} and the second isomorphism in Corollary~\ref{cor:splitting}
\[
f(x_{n+1},y_{n+1})P_{n+1}(I)\cong\bigoplus_a\bigoplus_{p}\C^{\binom{m_a-1}pr_a}\otimes U_{a,p}\cong\bigoplus_a\C[S_n]^{\oplus r_a}=\C[S_n]^{\oplus r}.
\]
This is (i). For (ii) let $V$ be an irreducible representation of $S_n$. The space $\Hom_{S_n}(V,P_{n+1}(I))$ is a module over $\C[z]$, where $z$ acts by $f(x_{n+1},y_{n+1})$. By (i), applied to $g(f)$ for $g\in\C[z]$, the rank of $g(z)$ on this module is $\dim V$ times the rank of $g(f)$ on $R/I$. A finite-dimensional $\C[z]$-module is determined up to isomorphism by the ranks of all $g(z)$. Hence $\Hom_{S_n}(V,P_{n+1}(I))\cong(R/I)^{\oplus\dim V}$ over $\C[z]$, and summation over $V$ gives (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}\textup{(i)} and Corollary~\ref{cor:combinations}]
By Lemma~\ref{lem:holes}(ii) the space of derivatives of $\Delta_{\mu,f}$ is isomorphic to $f(x_{n+1},y_{n+1})P_{n+1}(I_\mu)$, which is $\C[S_n]^{\oplus r}$ by Theorem~\ref{thm:B}. For $f=x^iy^j$ we have $\Delta_{\mu,f}=\pm\Delta_{\mu/ij}$, and the rank of $x^iy^j$ on $R/I_\mu$ is the number of cells in the shadow of $(i,j)$.
\end{proof}

\begin{remark}\label{rem:harmonics}
Choose distinct numbers $\alpha_0,\alpha_1,\dots$ and distinct numbers $\beta_0,\beta_1,\dots$. A bijection $T$ from $\{1,\dots,n+1\}$ to the cells of $\mu$ defines a point of $(\C^2)^{n+1}$ whose $r$-th component is $(\alpha_{c_1},\beta_{c_2})$ with $c=T(r)$. Let $X_{ij}$ be the set of these points for all $T$ such that $T(n+1)$ lies in the shadow of $(i,j)$. It has $k\,n!$ elements. By \cite[Theorem~4.2]{BBGHT99} the equality $\dim M_{\mu/ij}=k\,n!$ implies that the annihilator of $\partial_{x_{n+1}}^i\partial_{y_{n+1}}^j\Delta_\mu$ is the ideal of the leading forms of all polynomials that vanish on $X_{ij}$. Thus this ideal does not depend on the numbers $\alpha_r$ and $\beta_r$.
\end{remark}

\section{Simultaneous multiplication and intersections}\label{sec:induced}

For a finite planar algebra $A=R/I$ write $P_N(A)=P_N(I)$, where $N=\dim A=n+1$. In this section all isomorphisms forget the torus grading. The point of keeping the last pair of coordinates is that one can compare all further multiplications on an image at once.

\begin{theorem}\label{thm:induced}
Let $f\in A$, $D=A/\Ann_A(f)$ and $s=\dim D>0$. There is an isomorphism of $R\otimes\C[S_n]$-modules
\begin{equation}\label{eq:induced}
        f_N P_N(A)\ \cong\
       \operatorname{Ind}_{S_{s-1}}^{S_n} P_s(D).
\end{equation}
On the left $R$ acts in slot $N$ and $f_N=f(x_N,y_N)$. On the right it acts in slot $s$, which the inducing subgroup fixes. In particular the same isomorphism respects the images, kernels and their sums and intersections for every family of further functions of this slot.
\end{theorem}

For a support point $a$ put $W=\soc A_a$ and $m=\dim W$. To a line $\ell\subset W$ associate
\[
        M_\ell=P_n(A/\ell)^\vee\subset (R^{\otimes n})^\vee
\]
by dualizing the quotient of the polynomial ring. For the coordinate lines at a monomial ideal these are the usual Garsia--Haiman modules under the differential pairing. The formula below extends the $n!/d$ theorem of Guo, Kang, Su and Xiong \cite[Corollary~1.1]{GKSX26} to arbitrary configurations of lines.

\begin{theorem}\label{thm:arrangements}
For any nonempty collection of lines in $W$ spanning dimension $d$,
\[
      \dim\bigcap_\ell M_\ell=\frac{n!}{d},\qquad
      \dim\sum_\ell M_\ell=n!\sum_{i=1}^d\frac1i .
\]
Their ungraded $S_n$-characters depend only on $n,d$. The lattice of subspaces generated by the $M_\ell$ is distributive if and only if the distinct lines are independent.

More precisely, there are $S_n$-modules $U_{n,m,p}$ independent of $A,a$ such that all the $M_\ell$ at $a$ are given in a single space by
\begin{equation}\label{eq:arrangements}
       M_\ell=\bigoplus_{p=0}^{m-1}\bw^p(\ell^\perp)\otimes U_{n,m,p}^\vee
       \ \subseteq\
       \bigoplus_{p=0}^{m-1}\bw^p W^\vee\otimes U_{n,m,p}^\vee,\qquad
       \dim U_{n,m,p}=\frac{n!}{m\binom{m-1}p}.
\end{equation}
Here $\ell^\perp\subset W^\vee$ denotes the annihilator.
\end{theorem}

\subsection{Why the multiplicity spaces are universal}

Let $W_0$ be any $d$-dimensional subspace of $W$. Over $\PP(W_0)$ the family of quotients $A/\ell$ defines a map to $H_n$. The pullback of the tautological bundle has class
\[
                     (n+1)[\OO]-[\OO(-1)].
\]
By the generation of $H^*(H_n,\Q)$ by the Chern classes of this bundle on $H_n$ \cite[Section~6]{LS}, the Chern character of the pullback of every isotypic multiplicity bundle of $P_n$ is determined by $n,d$. Corollary~\ref{cor:splitting} splits this pullback into exterior powers of $Q_0=(W_0\otimes\OO)/\OO(-1)$, because the old quotient restricts to $Q_0$ plus a trivial bundle of rank $m-d$. The Chern characters of $\bw^pQ_0$, $0\le p<d$, are independent. Indeed
\[
       [\bw^pQ_0]=\sum_{i=0}^p(-1)^i\binom d{p-i}[\OO(-i)]
\]
and the characters $\exp(-iH)$ for $0\le i<d$ are independent modulo $H^d$ by the Vandermonde determinant, where $H=c_1(\OO(1))$. Thus the multiplicity spaces on this subspace are universal, and restriction gives
\begin{equation}\label{eq:upascal}
           U_{n,d,q}\cong\bigoplus_{p=0}^{m-1}
              U_{n,m,p}^{\oplus\binom{m-d}{p-q}}\qquad(0\le q<d).
\end{equation}
Binomial coefficients outside their range are zero.

\begin{proof}[Proof of Theorem~\ref{thm:arrangements}]
The map $R^{\otimes n}\to H^0(\PP(W),E)$ is surjective. Indeed on the completed family of Corollary~\ref{cor:splitting} the constant exterior tensors lift every section on the closed projective space. On that space $H^0(\bw^pQ)=\bw^p W$ for $p<m$ by the exterior sequence of the tautological line (the negative twists through $-(m-1)$ are acyclic). These lifts come from $P_N(A)$ by Proposition~\ref{prop:sections}. Any polynomial in the last slot can be replaced there by polynomials in the first $n$ slots by the trace identity \eqref{eq:trace}. Evaluating at $\ell$ is the quotient to $P_n(A/\ell)$, since it evaluates the same slot polynomials. Dualizing gives \eqref{eq:arrangements}.

If the span of the lines is $W_0$, the intersection of their exterior powers of annihilators is $\bw^p W_0^\perp$, by contraction. In the primal space the common kernel of the projections to $\bw^p(W/\ell)$ is the space of tensors divisible by $\det W_0$, interpreted as zero if $p<d$. This follows by taking a basis of lines in the collection and extending to a basis of $W$. Therefore both intersection and sum are unchanged on passing to this basis of lines. The intersection has character $U_{n,d,0}^\vee$ by \eqref{eq:upascal}. For independent lines the subspaces are coordinate subspaces in \eqref{eq:arrangements}, so inclusion-exclusion gives the character of the sum as well.

To compute the dimensions choose a monomial algebra of length $N$ with $m$ corners. Such a diagram exists because $N\ge\binom{m+1}2$. Indeed the local defining ideal has $m+1$ minimal generators by Hilbert--Burch and canonical duality. Its maximal minors in a minimal presentation belong to the $m$th power of the maximal ideal. Thus the staircase with $m$ corners fits, and one may extend its first row. For each $1\le d\le m$ use $d$ coordinate corners in \cite[Corollary~1.1]{GKSX26}. It follows that
\[
              \sum_p\binom{m-d}p\dim U_{n,m,p}=n!/d.
\]
The system is triangular. Its stated solution follows by integrating $t^p(1-t)^{m-1-p}$ over $[0,1]$ and summing by the binomial theorem. Inclusion-exclusion gives the harmonic sum. For a dependent set of distinct lines choose a circuit. In the summand $p=m-1$ the assignment $\ell\mapsto\bw^{m-1}\ell^\perp$ identifies the given lines up to a fixed determinant factor. One line lies in the sum of the others while its intersection with each is zero. This violates distributivity in that summand and hence in the whole direct sum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:induced}]
At a support point of $D$ put $d=\dim\soc D_a$. Multiplication by $f$ embeds $D_a$ into $A_a$, so $d\le m$. In Theorem~\ref{thm:structure} apply Theorem~\ref{thm:rank} to each summand. Its new presentation of the canonical module of $D_a$ has $m$ generators. Take a minimal list of length $d$ followed by zeros and apply \eqref{eq:stabilize}. The coefficient of $N_{d-q}$ for the minimal presentation is
\[
            \bigoplus_p U_{n,m,p}^{\oplus\binom{m-d}{p-q}}
                     \cong U_{n,d,q}.
\]
A point outside the support of $D$ contributes zero. Thus the image in question depends only on $D$ and $N$.

Now realize the same $D$ inside the direct product of $D$ with $N-s$ distinct reduced points off its support, using the idempotent of $D$ for $f$. The last slot must land in $D$. The other $N-s$ points occupy distinct slots among the first $n$. On each assignment the determinant functional factors, leaving the fibre $P_s(D)$ with its last slot fixed. Permuting the first $n$ slots gives precisely \eqref{eq:induced}. For $s=1$ this uses $P_1(D)=D$.
\end{proof}

\begin{corollary}\label{cor:betti}
At a point of $D$ of socle dimension $d$, the minimal Betti numbers of $f_NP_N(A)$ over the regular local plane are
\[
                      n!\left(\sum_{i=1}^d\frac1i\right)(1,2,1).
\]
For $f=1$ a single $S_n$-equivariant identification with $A\otimes\C[S_n]$ intertwines \emph{every} last-slot multiplication if and only if $A$ is Gorenstein.
\end{corollary}
\begin{proof}
The minimal number of generators is $\sum_q\binom dq\dim U_{n,d,q}=n!\sum_{i=1}^d1/i$ by the preceding decomposition and minimality. It equals the socle dimension of this module by the perfect determinant pairing on $P_s(D)$, induction of representations and local duality of the finite vector spaces. The two-variable Koszul complex gives the last Betti number as this socle dimension and the alternating sum is zero. For $f=1$ freeness forces every $d=1$. Conversely at $d=1$ the only summand is $N_1=D_a$ up to isomorphism and its coefficient is regular by Corollary~\ref{cor:splitting}.
\end{proof}

\section{Characters and atoms}\label{sec:characters}

\subsection{Weights}
The torus $(\C^*)^2$ acts on all objects attached to $I_\mu$, and characters are written in $t$ for the $x$-degree and $q$ for the $y$-degree. Let $s_1,\dots,s_m$ be the corners of $\mu$, let $V=\soc(R/I_\mu)$ with basis $p^{s_1},\dots,p^{s_m}$, and let $\xi_r=\wt(p^{s_r})$ be the weights. In the presentation $\theta_\mu$ of \eqref{eq:thetatau} the vector $e_r$ has weight $\xi_r^{-1}$. Since $\bw^rV^\vee\otimes\bw^mV\cong\bw^{m-r}V$, the equivariant form of Theorem~\ref{thm:structure} is
\begin{equation}\label{eq:equivariant}
P_{n+1}(I_\mu)\cong\bigoplus_{p=0}^{m-1}N_{m-p}(\theta_\mu)\otimes\bw^mV\otimes U_p .
\end{equation}
Let $u_p$ be the Frobenius characteristic of the bigraded $S_n$-module $U_p$. The line spanned by $p^{s_b}$ is a point of the closed fibre, its image under $\sigma$ is $I_{\mu-s_b}$, and the fibre of $Q$ there is $V/\C p^{s_b}$. Hence
\begin{equation}\label{eq:Hcorner}
\Ht_{\mu-s_b}=\sum_{p=0}^{m-1}e_p(\xi_r:r\ne b)\,u_p\qquad(1\le b\le m).
\end{equation}

\begin{lemma}\label{lem:chN}
Let $\tau$ be a partition of $k$ with corners $s_1,\dots,s_m$ of weights $\xi_1,\dots,\xi_m$. For $0\le p\le m-1$
\[
\ch\bigl(N_{m-p}(\theta_\tau)\otimes\bw^mV\bigr)=\sum_{b=1}^mc_{\tau,\tau-s_b}(q,t)\,e_p(\xi_r:r\ne b).
\]
\end{lemma}

\begin{proof}
Apply \eqref{eq:equivariant} and \eqref{eq:Hcorner} to $\tau$, with $n+1$ replaced by $k$, and denote the resulting characteristics by $u_p^\tau$. The restriction of $P_k(I_\tau)$ to $S_{k-1}$ has characteristic $\partial_{p_1}\Ht_\tau$, so \eqref{eq:pieri} gives
\[
\sum_{p}\ch\bigl(N_{m-p}(\theta_\tau)\otimes\bw^mV\bigr)\,u_p^\tau=\sum_bc_{\tau,\tau-s_b}\Ht_{\tau-s_b}=\sum_p\Bigl(\sum_bc_{\tau,\tau-s_b}\,e_p(\xi_r:r\ne b)\Bigr)u_p^\tau .
\]
The matrix $\bigl(e_p(\xi_r:r\ne b)\bigr)_{b,p}$ has determinant $\pm\prod_{r<b}(\xi_r-\xi_b)\ne0$, and the $m$ symmetric functions $\Ht_{\tau-s_b}$ are linearly independent over $\Q(q,t)$. By \eqref{eq:Hcorner} the $u_p^\tau$ are linearly independent as well, and the coefficients can be compared.
\end{proof}

For $p=0$ this is the identity $\sum_\rho c_{\tau\rho}=\sum_{(i,j)\in\tau}t^iq^j$ of Garsia and Haiman.

\begin{proof}[Proof of Theorem~\ref{thm:A}\textup{(ii)}]
Let $f=x^iy^j$ and let $\zeta=t^iq^j$ be its weight. Let $S$ be the set of corners of $\mu$ in the shadow of $(i,j)$ and $S^\circ$ the set of the other corners. We have $(I_\mu:f)=I_\tau$. In Theorem~\ref{thm:rank} the presentation $\theta''=\rho\,\theta_\mu$ maps $e_s$ to $0$ for $s\in S^\circ$, and for $s\in S$ to the functional dual to $p^{s-(i,j)}$. Thus $\theta''=\theta_\tau\oplus0$, where the vector $e_s$, $s\in S$, has weight $\xi_s^{-1}$ instead of the weight $(\xi_s/\zeta)^{-1}$ which it has in $\theta_\tau$. By \eqref{eq:stabilize}
\[
N_{m-p}(\theta'')\otimes\bw^mV=\bigoplus_{T\subseteq S^\circ}\Bigl(e_T\otimes\bw^{|S^\circ|}V_{S^\circ}\Bigr)\otimes\Bigl(N_{|S|-p''}(\theta_\tau)\otimes\bw^{|S|}V_S\Bigr),\qquad p''=p-|S^\circ\smallsetminus T|,
\]
where $V=V_S\oplus V_{S^\circ}$. The first factor has weight $\prod_{s\in S^\circ\smallsetminus T}\xi_s$. In the second factor the change of weights multiplies the character of Lemma~\ref{lem:chN} by $\zeta^{p''}$, so the character is
\[
\zeta^{p''}\sum_{b\in S}c_{\tau,\tau-b}\,e_{p''}\bigl(\xi_s/\zeta:s\in S\smallsetminus b\bigr)=\sum_{b\in S}c_{\tau,\tau-b}\,e_{p''}\bigl(\xi_s:s\in S\smallsetminus b\bigr).
\]
Summation over $T$ gives
\begin{equation}\label{eq:chNshadow}
\ch\bigl(N_{m-p}(\theta'')\otimes\bw^mV\bigr)=\sum_{b\in S}c_{\tau,\tau-b}\;e_p\bigl(\xi_s:s\ne b\bigr),
\end{equation}
where $s$ runs over all corners of $\mu$ different from $b$. By Lemma~\ref{lem:holes}(iii), \eqref{eq:equivariant}, Theorem~\ref{thm:rank} and \eqref{eq:Hcorner}
\[
C_{\mu/ij}=\sum_p\ch\bigl(N_{m-p}(\theta'')\otimes\bw^mV\bigr)\,u_p=\sum_{b\in S}c_{\tau,\tau-b}\sum_pe_p(\xi_s:s\ne b)\,u_p=\sum_{b\in S}c_{\tau,\tau-b}\,\Ht_{\mu-b}.\qedhere
\]
\end{proof}

\subsection{The recursion and the atoms}
Let $s_1,\dots,s_m$ be the corners in the shadow of $(i,j)$ from north-west to south-east, $s_r=(l_r,a_r)$, $\xi_r=t^{l_r}q^{a_r}$ and $\eta_r=t^{l_{r+1}}q^{a_r}$, as in Theorem~\ref{thm:C}. After cancellation the product formula for the Pieri coefficients becomes \cite[(I.44)]{BBGHT99}
\begin{equation}\label{eq:c-closed}
c_{\tau,\tau-s_b}=\gamma_b\,F_{ij}(\xi_b),\qquad
\gamma_b=\frac{\prod_{r=1}^{m-1}(\xi_b-\eta_r)}{\prod_{r\ne b}(\xi_b-\xi_r)},\qquad
F_{i'j'}(z)=\frac{(z-t^{l_1}q^{j'-1})(z-t^{i'-1}q^{a_m})}{(1-\frac1t)(1-\frac1q)\,t^{i'}q^{j'}\,z}.
\end{equation}

\begin{lemma}\label{lem:uniform}
Let $m$, $\gamma_b$ and $F_{i'j'}$ be defined by the corners in the shadow of $(i,j)$. Then
\[
C_{\mu/i'j'}=\sum_{b=1}^m\gamma_b\,F_{i'j'}(\xi_b)\,\Ht_{\mu-s_b}
\]
for $(i',j')\in\{(i,j),(i+1,j),(i,j+1),(i+1,j+1)\}$, where $C_{\mu/i'j'}=0$ if $(i',j')\notin\mu$.
\end{lemma}

\begin{proof}
If the shadow of $(i',j')$ contains all the corners $s_1,\dots,s_m$, this is Theorem~\ref{thm:A}(ii) together with \eqref{eq:c-closed} for the cell $(i',j')$. The shadow of $(i+1,j)$ contains all of them except $s_m$ if $l_m=i$. In this case $F_{i+1,j}(\xi_m)=0$, because $\xi_m=t^iq^{a_m}$. For $b<m$ the omission of $s_m$ multiplies $\gamma_b$ by $(\xi_b-\xi_m)/(\xi_b-\eta_{m-1})$, where $\eta_{m-1}=t^iq^{a_{m-1}}$, and it replaces the factor $\xi_b-t^iq^{a_m}=\xi_b-\xi_m$ of $F_{i+1,j}(\xi_b)$ by $\xi_b-t^iq^{a_{m-1}}=\xi_b-\eta_{m-1}$. The product does not change. If $m=1$, both sides are $0$. In the same way the shadow of $(i,j+1)$ omits $s_1$ if $a_1=j$, and then $F_{i,j+1}(\xi_1)=0$ and $\eta_1=t^{l_2}q^j$. For $(i+1,j+1)$ the two arguments are combined.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Since $D_x$ and $D_y$ are surjective, the characteristics of the kernels and of the atoms are \cite[Proposition~I.6]{BBGHT99}
\begin{equation}\label{eq:Kx}
\begin{aligned}
K^x_{ij}&=C_{\mu/ij}-t\,C_{\mu/i+1,j},&A^x_{ij}&=K^x_{ij}-K^x_{i,j+1},\\
K^y_{ij}&=C_{\mu/ij}-q\,C_{\mu/i,j+1},&A^y_{ij}&=K^y_{ij}-K^y_{i+1,j}.
\end{aligned}
\end{equation}
Expanding the numerator of $F_{i'j'}$, we find
\[
F_{ij}(z)-t\,F_{i+1,j}(z)=\frac{1}{1-\frac1q}\Bigl(q^{a_m-j}-\frac{t^{l_1}q^{a_m}}{q\,z}\Bigr),
\]
and therefore $F_{ij}-tF_{i+1,j}-F_{i,j+1}+tF_{i+1,j+1}=q^{a_m-j}=q^a$. By the symmetry between $x$ and $y$ we have $F_{ij}-qF_{i,j+1}-F_{i+1,j}+qF_{i+1,j+1}=t^{l_1-i}=t^l$. With Lemma~\ref{lem:uniform} we obtain
\[
A^x_{ij}=q^a\sum_{b=1}^m\gamma_b\,\Ht_{\mu-s_b},\qquad A^y_{ij}=t^l\sum_{b=1}^m\gamma_b\,\Ht_{\mu-s_b}.
\]
This is (iii), and it implies $t^lA^x_{ij}=q^aA^y_{ij}$. If the atoms are expressed by \eqref{eq:Kx} in terms of the four functions $C_{\mu/i'j'}$, the last identity becomes (i).

Let $\kappa(i,j)$ be the number of cells in the shadow of $(i,j)$. By Theorem~\ref{thm:A}(i) and \eqref{eq:Kx} the characters of $\mathbf A^x_{ij}$ and $\mathbf A^y_{ij}$ are the regular character multiplied by
\[
\kappa(i,j)-\kappa(i+1,j)-\kappa(i,j+1)+\kappa(i+1,j+1)=1 .
\]
This completes the proof of (ii). Finally $C_{\mu/00}=\partial_{p_1}\Ht_\mu$ by Theorem~\ref{thm:A}(ii) for $(i,j)=(0,0)$ and \eqref{eq:pieri}. By \eqref{eq:Kx} we have $C_{\mu/00}=\sum_{i\ge0}t^iK^x_{i,0}=\sum_{(i,j)\in\mu}t^iA^x_{ij}$, which is (iv).
\end{proof}

\begin{example}\label{ex:31}
Let $\mu=(3,1)$. Its corners $(1,0)$ and $(0,2)$ have the weights $\xi_1=t$ and $\xi_2=q^2$, and $\eta_1=1$. The shadow of $(0,0)$ contains both corners, and the shadows of the other three cells contain one corner each. Theorem~\ref{thm:C}(iii) gives
\begin{align*}
q^{-2}A^x_{00}=t^{-1}A^y_{00}&=\frac{t-1}{t-q^2}\,\Ht_{3}+\frac{q^2-1}{q^2-t}\,\Ht_{21}=s_3+(1+q)\,s_{21}+q\,s_{111},\\
A^x_{01}&=q\,\Ht_{21},\qquad A^x_{02}=\Ht_{21},\qquad A^x_{10}=\Ht_3 ,
\end{align*}
and $\partial_{p_1}\Ht_{31}=q^2\bigl(s_3+(1+q)s_{21}+q\,s_{111}\bigr)+(1+q)\,\Ht_{21}+t\,\Ht_3$ is a sum of four graded regular representations of $S_3$.
\end{example}

\section{Arbitrary sums and intersections of one-hole spaces}\label{sec:families}

The action of several functions in the last slot depends on the ideal they generate as a module over the plane. We first describe the dependence, including the subspaces given by functions in that ideal. We then use commuting matrices to bound every multiplicity.

\subsection{Exterior contractions}
Let $A=R/I$ have length $n+1$ and let $J$ be an ideal in a local factor $A_a$. Write $J^*=\Hom_\C(J,\C)$ with the transpose multiplication action. Choose generators $\lambda_1,\ldots,\lambda_d$ of $J^*$ over $R$. For $0\le p<d$ set
\begin{equation}\label{eq:flatten}
 L_p(J)=\iota_p(R\otimes\bw^{p+1}\C^d),\qquad
 \iota_p(b\otimes e_T)=
 \sum_{i\in T}(-1)^{\operatorname{pos}_T(i)-1}e_{T\setminus i}\otimes b\lambda_i
 \quad\text{in }\bw^p\C^d\otimes J^* .
\end{equation}
Here $T$ is in increasing order and positions start at one. Set $L_p=0$ outside this range. For $K\subseteq J$ use the restricted list on $K$, which still generates since $J^*\to K^*$ is onto. This gives surjections $L_p(J)\to L_p(K)$.

\begin{theorem}\label{thm:family}
Choose $d=\dim\soc J$ for $J\ne0$. With the modules of \eqref{eq:arrangements}, there is an isomorphism of $R\otimes\C[S_n]$-modules
\begin{equation}\label{eq:ideal}
 J P_{n+1}(A)\ \cong\ \bigoplus_{p=0}^{d-1}L_p(J)^*\otimes U_{n,d,p}.
\end{equation}
Under this isomorphism every subideal $K\subseteq J$ gives the subspace on the right obtained by the transposes of the restriction maps. Consequently the whole family depends only on $n$ and the $R$-module $J$ with its indicated submodules. Distinct support points contribute a direct sum.
\end{theorem}
\begin{proof}
Start with the $m=\dim\soc A_a$ generators of $A_a^*$ in Theorem~\ref{thm:structure}. Use their restrictions on $J$.
The dual of $J N_{m-p}$ is the quotient of $N_{p+1}$ by the subspace annihilated by $J$, by Theorem~\ref{thm:dimension}. In the pairing \eqref{eq:pairing}, varying the complementary exterior tensor reads every coordinate of the contraction of a $(p+1)$-vector. Pairing against its multiples by $J$ reads those coordinates restricted to $J$. Hence the quotient is precisely \eqref{eq:flatten}, and for each $K$ the map of quotients is restriction. This proves the formula with the initial list of length $m$.

Over the local ring change the list by an invertible matrix to the chosen $d$ generators followed by zeros. The induced changes of exterior basis commute with restriction to every $K$. Choosing $j$ of the zero generators splits the old $L_p$ into $\binom{m-d}j$ copies of the new $L_{p-j}$, summed over $j$. Formula~\eqref{eq:upascal} gives \eqref{eq:ideal}. The support idempotents separate the local factors.
\end{proof}

\begin{corollary}\label{cor:allideals}
For every ideal $J\subset A$ one has
\[
 J P_{n+1}(A)\hookrightarrow\C[S_n]^{\oplus \dim J}.
\]
The trivial multiplicity is $\dim J$ and the sign multiplicity is $\dim A/\Ann_A J$. The embedding is an isomorphism if and only if at every support point all ranks in \eqref{eq:flatten} equal $\binom{d-1}p\dim J_a$. This holds in particular if at each point $J_a$ or $J_a^*$ is cyclic.
\end{corollary}
\begin{proof}
For any $s$-dimensional $R$-module with $d$ chosen generators, the corresponding contraction has rank at most $\binom{d-1}p s$. Indeed its matrices use only the monomials $x^iy^j$ with $0\le i,j<s$ by Cayley--Hamilton. Vary the commuting matrices and the $d$ vectors in the product of the commuting variety with $(\C^s)^d$. Pairs with distinct joint eigenvalues and a common eigenbasis are dense by Gerstenhaber's theorem \cite{Ger}. On each eigenline the contraction is by a single covector and has rank $\binom{d-1}p$ when that covector is nonzero. Interpolation separates the eigenlines. The bound follows by specialization.

Apply this to $J_a^*$ and use \eqref{eq:ideal}. The sum of the $\binom{d-1}p U_{n,d,p}$ is regular, and every $U_{n,d,p}$ is nonzero. This proves the bound and the rank criterion. A cyclic $J_a$ is a principal ideal in that factor, so Theorem~\ref{thm:B} applies. A cyclic $J_a^*$ has $d=1$ and $L_0=J_a^*$.

Finally $P_{n+1}(A)^{S_n}=A$ by \eqref{eq:trace} and the regular character. The sign space is its $R$-dual by the perfect alternating multiplication pairing on the Procesi fibre \cite[Proposition~3.7.4]{Hai01}. Multiplication by an ideal on this dual has image $(A/\Ann_A J)^*$. Taking either isotype commutes with the sum of the images.
\end{proof}

\subsection{A character formula}
Use all $m$ corners of $\mu$ in \eqref{eq:flatten}, with $\lambda_i=\delta_{s_i}|_J$ and $e_i$ of weight $\xi_i^{-1}$. Let $J$ be the span of the monomials in $S$ and $T_\mu=\prod_{(i,j)\in\mu}t^iq^j$. Denote by $\omega_Z$ the involution transposing the Schur indices in $Z$. Then
\begin{equation}\label{eq:allunions}
 \operatorname{Frob}_{q,t}\mathcal M(B)
 =T_\mu\sum_{p=0}^{m-1}\ch L_p(J)\,
       \omega_Z u_p(Z;q^{-1},t^{-1}).
\end{equation}
Indeed the determinant twist in \eqref{eq:equivariant} cancels the weight of $\bw^m V^\vee$ in \eqref{eq:pairing}, so $J P_{n+1}$ has coefficient $L_p(J)^*$ at $U_p$. The injection $\Phi$ of Lemma~\ref{lem:holes} reverses the two degrees about the bidegree of $\Delta_\mu$ and tensors by sign. This proves \eqref{eq:allunions}. The $u_p$ are determined by \eqref{eq:Hcorner}. In the contraction matrix the entry $x^iy^j\delta_s|_J$ is $\delta_{s-(i,j)}$ if the latter cell is in $S$, and zero otherwise. Thus each column has at most $p+1$ nonzero entries. For intersections use the images of the transposed restriction matrices inside the common space for $J=A$ before applying $\Phi$.

\begin{proof}[Proof of Theorem~\ref{thm:union}]
The translates of rectangles in the statement record the monomials which act nontrivially on $J$. Indeed a south-west cell and its north-east translate in $S$ force the whole intervening rectangle into $S$. Thus $\dim A/\Ann_A J=|D(S)|$. The multiplicities and the implication from (ii) to (i) follow from Corollary~\ref{cor:allideals} and the sign twist. Regularity forces $|S|=|D(S)|$.

For each $w\ge1$ the height of column $w-1$ of $D(S)$ is the greatest number of consecutive rows of $S$ sharing an interval of $w$ columns. This is at most the number of rows of width at least $w$. Summing gives $|D(S)|\le|S|$. Equality forces equality for every $w$. In particular the nonempty rows are consecutive. Any two row intervals are nested, by taking $w$ to be the smaller width. Both endpoints move weakly to the left as one goes up a skew diagram. The first and last nonempty rows must therefore have a common left endpoint or a common right endpoint. By monotonicity all rows have this endpoint. These are the two possibilities in (iii).

In the first case $J$ is generated by its south-west monomial. In the second, the functional at its north-east cell generates $J^*$, since its translates by monomials give all dual cells. Corollary~\ref{cor:allideals} gives (ii) in both cases.
\end{proof}

\subsection{The obstruction to a common basis}
\begin{proof}[Proof of Theorem~\ref{thm:common}]
The transpose in Theorem~\ref{thm:family} lets us work with row spaces. Take $J=A=R/I_\mu$ in \eqref{eq:flatten}. The rows have indices $(U,b)$ with $|U|=p$, $b\in\mu$, and the columns have indices $(T,a)$ with $|T|=p+1$, $a\in\mu$. Here $a$ is the exponent of the multiplier and $b$ indexes a dual cell. By \eqref{eq:allunions} and its proof, the hole $c$ selects the span of the rows with $b\ge c$ coordinatewise. This description holds simultaneously for all $c$, up to tensoring with the same nonzero multiplicity space for each fixed $p$.

Write $[m]=\{1,\ldots,m\}$ and $s_U=\sum_{i\in U}s_i$. A nonzero entry has $T=U\cup\{i\}$ and $b=s_i-a$, so the matrix splits into blocks
\[
                       w=s_U+b=s_T-a.
\]
Within a block, $U$ determines $b$ and $T$ determines $a$. The entries are the incidence signs for deleting one element of $T$. Sums and intersections split over these blocks. For $p=0$ there is at most one row, and for $p=m-1$ at most one column.

For $m=3$ only $p=1$ remains. Its matrix is a vertex-edge incidence matrix on at most three vertices, with any missing rows omitted. Two nonzero rows always admit a common basis for their spans. If all three occur then $w\ge(u_1,v_3)$. The two strict inequalities of the theorem exclude columns $23$ and $12$, respectively, leaving at most one column. Choosing bases in each block and decomposing its graded multiplicity space proves the positive assertion.

Suppose one inequality fails. At $w=(u_1,v_3)$ the edge $13$ occurs, and so does at least one of $12,23$. Indeed $s_i+s_j-w\ge0$ is sufficient here, since $w\ge s_i,s_j$. Every vertex meets an edge, so each $b_i=w-s_i$ belongs to $\mu$. The three rows of this connected graph span three distinct lines in a plane, since their only relation is their sum. The $b_i$ are incomparable, so each of these holes selects just its own line.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.66cm,y=.66cm,font=\small]
\foreach \row/\width in {0/3,1/3,2/2,3/1}{
 \foreach \col in {1,...,\width}{
 \draw[fill=paleblue,draw=white] (\col-1,\row) rectangle ++(1,1);}}
\foreach \x/\y/\i in {2/0/1,1/1/2,0/2/3}{
 \draw[fill=accblue,draw=white] (\x,\y) rectangle ++(1,1);
 \node[text=white] at (\x+.5,\y+.5) {$b_{\i}$};}
\foreach \x/\y/\i in {0/3/1,1/2/2,2/1/3}{
 \node[text=accblue] at (\x+.5,\y+.5) {$s_{\i}$};}
\node at (7,2) {$\begin{array}{c|rr}
     &13&23\\ \hline
 b_1&-1&0\\ b_2&0&-1\\ b_3&1&1
 \end{array}$};
\begin{scope}[shift={(13,2)}]
\draw[accblue,thick] (-1.85,0)--(1.85,0) node[above] {$b_1$};
\draw[accblue,thick] (0,-1.7)--(0,1.7) node[right] {$b_2$};
\draw[accamber,thick] (-1.4,-1.4)--(1.4,1.4) node[right] {$b_3$};
\end{scope}
\end{tikzpicture}
\caption{The holes $b_i=(3,2)-s_i$ in $(3,3,2,1)$, the block at $(3,2)$ and the lines spanned by its rows. This is the only block with three distinct lines. Each has multiplicity $\dim U_{8,3,1}=6720$.}
\label{fig:lines}
\end{figure}

For $m\ge4$ take $p=m-2$, $h=(u_2,v_3)$ and $w=s_{[m]}-h$. Name columns and rows by the indices omitted. Column $i$ has exponent $h-s_i$, so only columns $2,3$ occur. Row $ij$ has cell $b_{ij}=s_i+s_j-h$. The three cells
\[
 b_{13}=(u_1+u_3-u_2,v_1),\quad b_{23}=(u_3,v_2),\quad
 b_{24}=(u_4,v_2+v_4-v_3)
\]
lie in $\mu$. The respective rows use column $3$, both columns and column $2$.
Each of the three holes selects just that row among the nonzero rows. Indeed two pairs sharing an index give incomparable cells. A nonzero row disjoint from $13$ must be $2j$ with $j\ge4$ and has smaller first coordinate. One disjoint from $24$ must be $13$ or $3j$ with $j\ge5$, with smaller second or first coordinate, respectively. None is disjoint from $23$.

In either case, writing $X,Y,Z$ for the three spaces, we obtain
\[
          (X\cap Y)+(X\cap Z)\ \subsetneq\ X\cap(Y+Z).
\]
On the indicated block the left side is zero and the right side contains a line tensored with the entire multiplicity space. Coordinate subspaces satisfy equality, which proves the claim even for an ungraded basis.
\end{proof}

\section{The direct sum decomposition}\label{sec:bases}

In this section we prove Theorem~\ref{thm:D}. Fix a partition $\mu$ of $n+1$ with corners $s_1,\dots,s_m$ and a cell $(i,j)\in\mu$, and let $S$ be the set of corners in the shadow of $(i,j)$. We put $P=P_{n+1}(I_\mu)$ and use the surjection $\cP\to P$ and the injection $\Phi:P\to\cP$ of Lemma~\ref{lem:holes}. For a set $A$ of corners let $e_A\in\bw^{|A|}V$ be the exterior product of the elements $p^s$, $s\in A$, of $V=\soc(R/I_\mu)$, and let $A^c$ be the complement of $A$ in $\{s_1,\dots,s_m\}$.

\subsection{Coordinate subspaces}
All relations between the generators $e_r$ of $G$ in $\omega_{I_\mu}$ have coefficients in the maximal ideal $(x,y)$, so $N_r(\theta_\mu)/(x,y)N_r(\theta_\mu)=\bw^rV^\vee$. By Theorem~\ref{thm:structure}
\begin{equation}\label{eq:Afibre}
\mathbb A:=P/(x_{n+1},y_{n+1})P\cong\bigoplus_{p=0}^{m-1}\bw^pV\otimes U_p=\bigoplus_{A}e_A\otimes U_{|A|},
\end{equation}
where $A$ runs over the proper subsets of $\{s_1,\dots,s_m\}$. For a family $\mathcal F$ of such subsets let $W_{\mathcal F}\subset\cP$ be the preimage of $\bigoplus_{A\in\mathcal F}e_A\otimes U_{|A|}$ under $\cP\to P\to\mathbb A$. Sums and intersections of these spaces correspond to unions and intersections of families.

Let $s$ be a corner. The surjection $P=P_{n+1}(I_\mu)\to P_n(I_{\mu-s})$ is the restriction of sections of $E$ to the point $s$ of $\PP(V)$, where the fibre of $\bw^pQ$ is $\bw^p(V/\C p^s)$. Hence it factors through $\mathbb A$, and
\begin{equation}\label{eq:Ms}
M_{\mu-s}=W_{\{A\,:\,s\in A\}}^{\perp}.
\end{equation}

\subsection{The leading ideals}
We write $c'\succ c$ for cells $c,c'$ if $c'_1>c_1$, or if $c'_1=c_1$ and $c'_2>c_2$. If $c'\ne c$ lies in the shadow of $c$, then $c'\succ c$. For a cell $c$ in the shadow of $(i,j)$ put
\[
F_{\succeq c}=\sum_{c'\succeq c}\cP\,p^{c'},\qquad F_{\succ c}=\sum_{c'\succ c}\cP\,p^{c'},\qquad L_c=\{w\in\cP:\ w\,p^c\in F_{\succ c}\},
\]
where $c'$ runs over cells in the shadow of $(i,j)$ and $p^{c'}$ stands for the element $x_{n+1}^{c'_1}y_{n+1}^{c'_2}$ of $P$. Since $\cP\to P$ is surjective, $\cP\,p^{c'}=p^{c'}P$.

\begin{lemma}\label{lem:leading}
$L_c=W_{\mathcal F_c}$ with $\mathcal F_c=\{A:\ c\notin D_{ij}(S\smallsetminus A)\}$.
\end{lemma}

\begin{proof}
Let $f=x^iy^j$ and $c=(i,j)+\bar c$. By Theorems~\ref{thm:structure} and~\ref{thm:rank} the map $f\,w\mapsto\res w$ is an isomorphism from $fP$ to $\bigoplus_pN_{m-p}(\theta'')\otimes U_p$, up to a twist by $\bw^mV$. It maps $p^cw$ to $p^{\bar c}\res w$. As in Section~\ref{sec:characters} we have $\theta''=\theta_\tau\oplus0$, where $\tau$ is the partition formed by the shadow. By \eqref{eq:stabilize} and Corollary~\ref{cor:basis} the elements
\begin{equation}\label{eq:basisN}
p^{\bar c}\,e_B,\qquad |B|=r,\quad \bar c\in D_\tau(B\cap S),
\end{equation}
form a basis of $N_r(\theta'')$. Here $B$ is a set of corners, $e_B$ is the exterior product of the vectors $e_s\in G$ with $s\in B$, and $D_\tau$ denotes the diagrams \eqref{eq:DT} of $\tau$, so that $D_{ij}(T)=(i,j)+D_\tau(T)$. If $\bar c\notin D_\tau(B\cap S)$, then Lemma~\ref{lem:straightening} expresses $p^{\bar c}e_B$ by elements \eqref{eq:basisN} whose first exponent is larger than $\bar c_1$. Consequently $F_{\succ c}$ corresponds to the span of all basis elements with exponent $\succ\bar c$. Let $w\in\cP$, and let $\sum_Be_B\otimes u_B$ be its image in $\mathbb A$, where the identification $\bw^rV^\vee\otimes\bw^mV\cong\bw^{m-r}V$ takes $e_B$ to $\pm e_{B^c}$. Modulo $F_{\succ c}$ the element $w\,p^c$ corresponds to $\sum p^{\bar c}e_B\otimes u_B$, where the sum is over the sets $B$ with $\bar c\in D_\tau(B\cap S)$. So $w\in L_c$ if and only if $u_B=0$ for all these $B$. With $A=B^c$ we have $B\cap S=S\smallsetminus A$, and the claim follows.
\end{proof}

\begin{lemma}\label{lem:upset}
Let $\cT_c=\{T\subseteq S:\ c\in D_{ij}(T)\}$. If $T\in\cT_c$ and $T\subseteq T'\subseteq S$, then $T'\in\cT_c$. Moreover
\[
L_c^\perp=\sum_{T\in\cT_c}\ \bigcap_{s\in T}M_{\mu-s}=\bigoplus_{T\in\cT_c}M^T_S .
\]
\end{lemma}

\begin{proof}
The columns of $D_{ij}(T)$ have the heights $l_s-i+1$, $s\in T$, each repeated as often as the width of the rectangle of $s$, in weakly decreasing order. If rectangles are added, the height of the column with a given index does not decrease. Hence $D_{ij}(T)\subseteq D_{ij}(T')$, which proves the first claim.

A set $A$ belongs to $\mathcal F_c$ if and only if $S\smallsetminus A\notin\cT_c$. Since $\cT_c$ is closed under passing to larger sets, this means that $S\smallsetminus A$ contains no $T\in\cT_c$, that is, $A\cap T\ne\emptyset$ for all $T\in\cT_c$. Therefore
\[
L_c=\bigcap_{T\in\cT_c}\ \sum_{s\in T}W_{\{A:s\in A\}},
\]
and the first equality follows from \eqref{eq:Ms}, because taking orthogonal complements exchanges sums and intersections.

Put $N_T=\bigcap_{s\in T}M_{\mu-s}$. The spaces $M_{\mu-s}$ generate a distributive lattice, because the spaces $W_{\mathcal F}$ form one. Hence
\[
N_T\cap\sum_{s\in S\smallsetminus T}M_{\mu-s}=\sum_{T'\supsetneq T}N_{T'}\qquad\text{and}\qquad N_T=M_S^T\oplus\sum_{T'\supsetneq T}N_{T'},
\]
where $T'$ runs over subsets of $S$. By descending induction $N_T=\sum_{T'\supseteq T}M_S^{T'}$, and $\sum_{T\in\cT_c}N_T=\sum_{T\in\cT_c}M_S^T$. By \eqref{eq:Ms} the dimension of $\sum_{T\in\cT}N_T$, for a family $\cT$ that is closed under passing to larger sets, is the sum of $\dim U_{|A|}$ over all $A$ with $S\smallsetminus A\in\cT$. It follows that $\dim M^T_S$ is the sum of $\dim U_{|A|}$ over all $A$ with $S\smallsetminus A=T$, and that the sum over $\cT_c$ is direct.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:D}}
The ideals $L_c$ are homogeneous and are defined over $\Q$, and the form $\langle\ ,\ \rangle$ is positive definite over $\Q$. Hence $\cP=L_c\oplus L_c^\perp$, and $w\mapsto w\,p^c$ induces an isomorphism from $L_c^\perp$ to $F_{\succeq c}/F_{\succ c}$. Since $F_{\succeq(i,j)}=p^{(i,j)}P$, we obtain
\[
p^{(i,j)}P=\bigoplus_{c}L_c^\perp\,p^c ,
\]
where $c$ runs over the shadow of $(i,j)$, and $w\mapsto w\,p^c$ is injective on $L_c^\perp$. We apply $\Phi$. By Lemma~\ref{lem:holes}(i) it maps $p^{(i,j)}P=\cP\,p^{(i,j)}$ onto $M_{\mu/ij}$ and $w\,p^c$ to $\pm w(\partial)\Delta_{\mu/c}$. With Lemma~\ref{lem:upset} this gives
\[
M_{\mu/ij}=\bigoplus_cL_c^\perp(\partial)\Delta_{\mu/c}=\bigoplus_c\bigoplus_{T\in\cT_c}M_S^T(\partial)\Delta_{\mu/c},
\]
and the pairs $(c,T)$ with $T\in\cT_c$ are the pairs with $c\in D_{ij}(T)$. Since $D_{ij}(\emptyset)=\emptyset$, only non-empty sets $T$ occur.\qed

\medskip
The second decomposition proposed in \cite[Section~2]{BBGHT99}, with the roles of $x$ and $y$ interchanged, follows by applying Theorem~\ref{thm:D} to the transposed partition.

\section{Lattice diagrams with a different structure}\label{sec:counterexample}

\subsection{Proof of Theorem~\ref{thm:E} for $b=2$}
Let $L=\{(0,1),(1,0),(1,2)\}$. Up to a scalar factor, $\Delta_L$ is
\[
\Delta=x_2x_3A_1+x_1x_3A_2+x_1x_2A_3,\qquad
A_1=y_1(y_3^2-y_2^2),\quad A_2=y_2(y_1^2-y_3^2),\quad A_3=y_3(y_2^2-y_1^2).
\]
Let $g$ be the $3$-cycle $1\mapsto2\mapsto3\mapsto1$. It maps $A_1\mapsto A_2\mapsto A_3\mapsto A_1$ and fixes $\Delta$. We determine the dimension of $M_L$ and the trace of $g$ in every bidegree. The map $w\mapsto w(\partial)\Delta$ induces an isomorphism from $M_L$ to $\sgn\otimes M_L$ which takes the bidegree $(r,s)$ to $(2-r,3-s)$. As $g$ is even, the bidegrees $(r,s)$ and $(2-r,3-s)$ have the same dimension and the same trace.

\emph{Degree $0$ in $x$.} This part is spanned by the derivatives of $A_1,A_2,A_3$. In $y$-degree $3$ we find the independent polynomials $A_1,A_2,A_3$. In $y$-degree $2$ the first derivatives of the $A_i$ span the space with basis $y_1y_2$, $y_1y_3$, $y_2y_3$, $y_1^2-y_2^2$, $y_2^2-y_3^2$. In $y$-degrees $1$ and $0$ we obtain all linear forms and the constants. The dimensions are $3,5,3,1$, and the traces of $g$ are $0,-1,0,1$. The sums are $12$ and $0$.

\emph{Degree $2$ in $x$.} By duality the sums are again $12$ and $0$.

\emph{Degree $1$ in $x$.} Let $B_i=\partial_{x_i}\Delta$, so $B_1=x_3A_2+x_2A_3$, and $B_2$, $B_3$ arise by cyclic permutation. In $y$-degree $3$ this part has the basis $B_1,B_2,B_3$ and the trace $0$. In $y$-degree $2$ it is spanned by the nine polynomials $\partial_{y_j}B_i$. We have
\[
\begin{aligned}
\partial_{y_1}B_1&=2x_3y_1y_2-2x_2y_1y_3,\\
\partial_{y_2}B_1&=x_3(y_1^2-y_3^2)+2x_2y_2y_3,\\
\partial_{y_3}B_1&=x_2(y_2^2-y_1^2)-2x_3y_2y_3,
\end{aligned}
\]
and the other six polynomials arise by cyclic permutation. The six polynomials with $i\ne j$ are linearly independent modulo the span of all $x_ay_by_c$ with $b\ne c$: for every $a$ precisely two of them contain a term $x_a(y_b^2-y_c^2)$, and these two terms are independent. The three polynomials with $i=j$ lie in this span and satisfy the single relation
\[
\partial_{y_1}B_1+\partial_{y_2}B_2+\partial_{y_3}B_3=0 .
\]
So the dimension is $8$. The nine polynomials are permuted by $g$ without fixed points and $g$ fixes the relation, so the trace is $-1$. By duality the $y$-degrees $3,2,1,0$ have the dimensions $3,8,8,3$ and the traces $0,-1,-1,0$. The sums are $22$ and $-2$.

Altogether $\dim M_L=12+22+12=46$ and the trace of $g$ is $-2$. Since $46$ is not divisible by $6$, the module is not a direct sum of regular representations.\qed

\subsection{The three-cell family for $b\ge3$}
Let $b\ge3$ and replace the squares in the $A_i$ by $b$th powers. We keep the cyclic order $(i,j,k)$ of $(1,2,3)$. By apolarity bidegree $(r,d)$ is dual up to sign to $(2-r,b+1-d)$.

In $x$-degree zero the dimensions at $y$-degrees $0,1,b+1$ are $1,3,3$, with traces $1,0,0$. For $2\le d\le b$ the mixed monomials are all $y_i y_j^{d-1}$ with $i\ne j$, giving six except at $d=2$, where they give three. The pure powers span a three-dimensional space for $d<b$, and at $d=b$ only their differences occur. These descriptions follow by differentiating the variable of exponent $b$, the linear variable, or both in $A_i$. Each orbit of three monomials has trace zero. The differences at $d=b$ have trace $-1$. Thus the dimension is $9b-6$ and the trace is zero, also in $x$-degree two by duality.

In $x$-degree one the three cyclic generators are
\[
 B_i=x_k y_j(y_i^b-y_k^b)+x_j y_k(y_j^b-y_i^b).
\]
At differentiation order zero their dimension is three. At order one it is nine. Indeed the six off-diagonal derivatives have independent pure-power parts as in the case $b=2$. The three diagonal derivatives now have disjoint supports, since $b-1>1$. The traces are zero, and the same holds at orders $b+1,b$ by duality.

For differentiation order $2\le r\le b-1$ put $d=b+1-r$. The following table lists the spans, up to nonzero factors, grouped by disjoint monomial supports. In the middle two rows we allow all ordered distinct indices.
\[
\begin{array}{lll}
\toprule
\text{derivative of }B_i&\text{spanning polynomials}&\text{dimension}\\ \midrule
 \partial_{y_i}^r& y_i^{d-1}(x_k y_j-x_j y_k)&3-{\bf1}_{d=2}\\
 \partial_{y_j}^r & x_j y_j^{d-1}y_k&6\\
 \partial_{y_i}^{r-1}\partial_{y_j}&x_k y_i^d&6\\
 \partial_{y_j}^{r-1}\partial_{y_k}
    & x_j y_j^d\ \text{or their differences if }r=2&3-{\bf1}_{r=2}\\
\bottomrule
\end{array}
\]
Every nonzero derivative is listed, since each monomial has one linear and one higher power of a $y$-variable. In the first row the three cyclic terms have disjoint supports unless $d=2$, when their sum vanishes and any two are independent. In the last row both monomials survive precisely at $r=2$. Each loss of one dimension removes a fixed line and hence lowers the trace by one. The two losses count separately even when $b=3$. The dimension in $x$-degree one is therefore $2(3+9)+18(b-2)-2=18b-14$, with trace $-2$. Adding the three degrees proves Theorem~\ref{thm:E}.\qed

The regularity holds for every diagram with one hole in a partition by Theorem~\ref{thm:A}, and for every diagram whose cells lie in one column or in one row by \cite{BGT00}.

\subsection{Several holes}
Let $\mu$ be a partition of $n+k$, let $s$ be the number of cells in the shadow of $(i,j)$, and let $M^k_{ij}$ be the sum of the spaces $M_{\mu\smallsetminus K}$ over all sets $K$ of $k$ cells in this shadow. For $k=1$ this is $M_{\mu/ij}$. Aval \cite{Ava02} proved the inequality $\dim M^k_{ij}\le\binom sk\,n!$, showed that equality implies that $M^k_{ij}$ is a direct sum of regular representations, and stated the following conjecture, which is due to F.~Bergeron.

\begin{question}[{\cite[Conjecture~3.8]{Ava02}}]\label{q:several}
Is $\dim M^k_{ij}=\binom sk\,n!$ for all $\mu$, $(i,j)$ and $k$?
\end{question}

By Theorem~\ref{thm:A} the answer is positive for $k=1$. The space $M^k_{ij}$ also has an interpretation in terms of the Procesi bundle. Put $z=\prod_{r=1}^kx_{n+r}^iy_{n+r}^j$. By the Laplace expansion of $\Delta_\mu$ along the last $k$ rows, an element $w\in\cP$ annihilates $z$ in $P_{n+k}(I_\mu)$ if and only if $w(\partial)\Delta_{\mu\smallsetminus K}=0$ for all $K$. By \eqref{eq:trace} the map $\cP\to P_{n+k}(I_\mu)^{S_k}$ is surjective. Hence $M^k_{ij}\cong\bigl(z\,P_{n+k}(I_\mu)\bigr)^{S_k}$. The multiplicity of an irreducible representation of $S_k$ in $z\,P_{n+k}(I_\mu)$ can only drop if $I_\mu$ and $z$ arise as limits of a grid of distinct points and a product of linear factors, as in Remark~\ref{rem:harmonics}. So an affirmative answer to the following question implies one to Question~\ref{q:several}.

\begin{question}\label{q:general}
Let $I\in H_{n+k}$, let $f\in R$, and let $s$ be the rank of $f$ on $R/I$. Is $n!\,k!\binom sk$ the rank of $\prod_{r=1}^kf(x_{n+r},y_{n+r})$ on $P_{n+k}(I)$?
\end{question}

For $k=1$ this is Theorem~\ref{thm:B}, and the formula holds for all $k$ if $I$ is the ideal of $n+k$ distinct points.

\subsection{Removing points from the image of multiplication}\label{ss:multiple}
Write $N=n+k$, $A=R/I$, $D=R/(I:f)$ and $s=\dim D$. Thus multiplication by $f$ identifies $D$ with the ideal $fA$. Write $f_i=f(x_i,y_i)$, $z=f_{n+1}\cdots f_N$, and $(s)_k=s(s-1)\cdots(s-k+1)$. We use $P_0=\C$. A finite algebra is curvilinear if each of its local factors is a truncated polynomial algebra in one variable.

\begin{theorem}\label{thm:multi}
The rank in Question~\ref{q:general} equals $n!(s)_k$ in each of the following cases:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item $k\ge s$,
\item $k=2$ and $D$ is Gorenstein,
\item $D$ is curvilinear and $k$ is arbitrary.
\end{enumerate}
At $k=s$ there is an isomorphism of algebras, equivariant for $S_n\times S_k$,
\begin{equation}\label{eq:split}
 P_N(I)/\Ann(z)\ \cong\ P_n(I+(f))\otimes P_k(I:f).
\end{equation}
Consequently Question~\ref{q:several} has an affirmative answer for two holes in any rectangular shadow, for any number in a shadow consisting of a single row or column, and whenever all shadow cells are removed.
\end{theorem}

We work with finite free quotient algebras of $T[x,y]$ over a local Artin $\C$-algebra $T$. Write $P_j(C)$ for the pullback of the Procesi bundle to the point of $H_j$ defined by such an algebra $C$ of rank $j$. Its algebra structure admits the following description. Choose a trivialization of $\det C$ and define
\[
 \lambda_C:C^{\otimes j}\longrightarrow T,\qquad
   c_1\otimes\cdots\otimes c_j\longmapsto\det(c_1,\ldots,c_j).
\]
Then $P_j(C)$ is the quotient of $C^{\otimes j}$ by the radical of the form $\lambda_C(uv)$. Indeed the slots give a surjection to the Procesi algebra. The alternating projection of multiplication gives a perfect pairing with values in $\det C$ by Haiman's duality for the isospectral Hilbert scheme \cite{Hai01}. Its composite on the slots is the exterior product up to a unit, as is seen on the distinct-point locus and hence universally by density. This description commutes with pullback since the quotient and its perfect pairing are locally free.

\begin{proof}[Proof of Theorem~\ref{thm:multi}\textup{(i)}]
For $k>s$ every determinant with the last $k$ arguments in $fA$ vanishes. For $k=s$ the functional $\lambda_A(z\,\cdot)$ factors into the determinant of the first $n$ arguments in $A/fA$ and that of the last $k$ arguments in $D$, up to a nonzero scalar. The corresponding forms are tensor products, so quotienting by their radicals proves \eqref{eq:split}. Taking dimensions proves the rank formula.
\end{proof}

For further removals the rank calculation for one point must also hold over nonreduced bases. We record why this follows from the proof of Theorem~\ref{thm:B}.

\begin{lemma}\label{lem:relative}
Suppose $A$ has rank $N$ over $T$ and $fA$ is a direct summand over $T$ of rank $s$. Multiplication by $f_N$ on $P_N(A)$ has image a direct summand of rank $s(N-1)!$ over $T$.
\end{lemma}
\begin{proof}
For $N=1$ this is immediate. Otherwise the map to $H_N$ factors through the completed local ring at the closed point. Before reduction to the closed fibre, the splitting of Corollary~\ref{cor:splitting} and Proposition~\ref{prop:sections} express $P_N$ over this completed ring as the sum of the $N_r(\theta_a)\otimes U_{a,p}$, $r=m_a-p$. The last slot acts through the algebra of the universal family. These are isomorphisms of modules, so they pull back to $T$.

We give the base change details for the target of the restriction map as well. If $C$ is a finite free planar quotient over $T$ and $\theta$ presents its $T$-dual, the module $N_r(\theta)$ is free with a perfect complementary pairing. Indeed one may first choose the presentation on a neighbourhood in the Hilbert scheme and pull back. The kernel commutes with base change because the target is free over the base, and exterior powers and cokernels commute with base change. The universal claim is the families argument of Theorem~\ref{thm:dimension}. For a different presentation work at each support point in the completed polynomial ring. Two generating lists of a fixed length differ by an invertible matrix, since each reduces to a minimal list followed by zeros by Nakayama's lemma. Extra generators are handled by \eqref{eq:stabilize}. This proves the assertion for the given presentation.

Now $D=A/\Ann_A(f)$ is free over $T$ and the injection $D\to A$ by $f$ is split over $T$. Dualizing gives a surjection. Apply \eqref{eq:adjoint} over $T$, which is the same identity of contractions. On each summand multiplication by $f$ factors, via the two perfect pairings, as restriction followed by the transpose of the complementary restriction. Both restrictions are split surjections over $T$ onto free modules, so the image is a direct summand with rank given by its closed fibre. Theorem~\ref{thm:B} gives the stated rank.
\end{proof}

\begin{lemma}\label{lem:remove}
Keep the hypotheses of Lemma~\ref{lem:relative} and suppose $s>0$ and $D$ has a perfect multiplication pairing $D\times D\to T$, $(a,b)\mapsto\lambda(ab)$. Choose dual $T$-bases $u_i,v_i$ for the pairing and put
\[
 e=\sum_i u_i\otimes f v_i\in D\otimes_T A,\qquad
 A'=(D\otimes_T A)/De .
\]
Here $fv_i$ uses the injection $D\to fA$. Then $A'$ is a planar quotient free of rank $N-1$ over $D$, and
\[
 P_N(A)/\Ann(f_N)\ \cong\ P_{N-1}(A')
\]
as algebras over $D$, with the last slot on the left giving the $D$-action. Moreover $fA'$ is a direct summand of rank $s-1$ over $D$.
\end{lemma}
\begin{proof}
For $a\in A$ with image $\bar a\in D$ one has $(1\otimes a)e=(\bar a\otimes1)e$ by adjointness for the multiplication pairing. Thus $De$ is an ideal. Choose the basis $u_i$ to include $1$. The vectors $fv_i$ are a basis of the direct summand $fA$, so $e$ generates a free summand over $D$ even inside $D\otimes_T fA$. This proves the two rank claims.

Project the first $N-1$ slots to $A'$ and the last one to $D$. This gives a surjection onto the tensor algebra of the $N-1$ slots over $D$. The determinant on $A'$ can be taken by adjoining the last column $e$ in $D\otimes_T A$. Thus for $a_1,\ldots,a_N\in A$,
\[
 \lambda\bigl(\bar a_N\det(a_1,\ldots,a_{N-1},e)\bigr)
       =\det(a_1,\ldots,a_{N-1},f a_N)
\]
by duality of the bases. Composing a perfect $D$-valued multiplication pairing with $\lambda$ gives a perfect $T$-valued pairing. Consequently the radicals give precisely the asserted isomorphism. If $D$ is a product of local algebras the argument applies on each factor.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multi}\textup{(ii), (iii)}]
For two points use Lemma~\ref{lem:remove} over $\C$, then Lemma~\ref{lem:relative} over $D$. The second image has rank $(s-1)(N-2)!$ over $D$. Its dimension is $s(s-1)(N-2)!$.

For the induction in (iii) allow the base $T$ of Lemma~\ref{lem:relative} and suppose the closed fibre of $D$ is curvilinear. A Frobenius functional on that fibre lifts to a functional giving a perfect multiplication pairing, since its determinant is a unit. At a closed point of $\Spec D$ the new algebra $A'/\Ann_{A'}(f)$ is the old closed fibre of $D$ divided by one socle line at that point. Indeed $e$ specializes to a nonzero vector in $fA$ annihilated by the maximal ideal there, and the image of $f$ is divided by precisely this line. Removing the socle of $\C[t]/(t^a)$ decreases $a$ by one, omitting the factor when $a=1$. The new fibre is again curvilinear. Induction now gives an image free of rank $(s-1)_{k-1}(N-k)!$ over $D$, hence of rank $(s)_k(N-k)!$ over $T$. To maintain the direct summand property in this induction, the quotient by $\Ann(f_N)$ identifies with the first image by multiplication, which is split over $T$ by Lemma~\ref{lem:relative}. The remaining image splits over $D$ by induction and therefore over $T$.

For a monomial shadow the algebra $D$ has the translated shadow as its monomial basis. A rectangle gives $\C[x,y]/(x^a,y^b)$, which is Gorenstein, and a row or column gives a curvilinear algebra. On specialization from the grid each isotypic multiplicity for $S_n\times S_k$ can only drop. Equality of the total dimensions thus gives equality in every type. At distinct points the allowed orderings form $\binom sk$ free orbits of $S_n\times S_k$, so taking $S_k$-invariants proves the claims for several holes.
\end{proof}

\subsection{Separating the support with the marked algebra fixed}\label{ss:fixedD}
Write $c=N-s$, $r=s-k$ and let
\[
   M=P_N(A)/\Ann(z),\qquad
   M^{\rm ind}=\operatorname{Ind}_{S_r}^{S_n}P_s(D),\qquad
   B_k=D^{\otimes k}.
\]
We assume $k\le s$. The last $k$ slots act through $B_k$ on both modules. The group $S_k$ permutes the factors of $B_k$. The isomorphism $M\to zP_N(A)$ given by multiplication is understood without a grading shift throughout the ungraded comparisons.

\begin{theorem}\label{thm:fixedD}
Let $e$ be any idempotent of $\C[S_n]$. For every rectangular matrix $Q$ over $B_k$ acting on the indicated direct sums,
\begin{equation}\label{eq:allmatrices}
               \rk(Q\mid eM)\le \rk(Q\mid eM^{\rm ind}).
\end{equation}
Equality for all $Q$ implies $eM\simeq eM^{\rm ind}$ over $B_k\rtimes S_k$. For $e=1$ the isomorphism can also be taken $S_n$-equivariant.
\end{theorem}

The point is to keep even the nilpotents of $D$ fixed as the support separates. This permits arbitrary systems of linear equations over the marked algebra.

\begin{proof}
First work at one support point in the completed plane $R_0=\C[[x,y]]$, taking the point as origin. Write $I$ for the ideal of $A$, $J=I+(f)$ for that of $C=A/fA$ and $K=I:f$ for that of $D$. Suppose $0<s<N$ locally. There is a surjection
\[
                    J\longrightarrow R_0/K,\qquad af+g\longmapsto\bar a
                             \quad(g\in I).
\]
Thus $f$ is a minimal generator and we can take all the other minimal generators $g_1,\ldots,g_h$ in $I$. Write their Hilbert--Burch matrix, with $f$ first, as
\[
                 \begin{pmatrix}u\\ W\end{pmatrix},
                 \qquad W\text{ square of size }h .
\]
The entries of $u$ belong to $K$ by the displayed map. Normalize the signed maximal minors to the chosen list by a unit. Over $R_0[[t]]$ replace $W$ by $W+t\,{\rm Id}$, and call the resulting signed minors $f_t,g_{1,t},\ldots,g_{h,t}$ with the same normalization. Put
\[
 J_t=(f_t,g_{1,t},\ldots,g_{h,t}),\qquad
 I_t=(K f_t,g_{1,t},\ldots,g_{h,t}).
\]
The minors have height two, since adjoining $t$ gives height three and the maximal minor bound is two. Hilbert--Burch gives their relations and makes $R_0[[t]]/J_t$ Cohen--Macaulay of dimension one. The parameter $t$ is regular and the special fibre has finite length, so this quotient is finite free over $\C[[t]]$ by completeness. The relations still have first entries in $K$, whence $J_t/I_t=D[[t]]$ via multiplication by $f_t$. It follows that the quotient by $I_t$ is finite free as well. Its special fibre is $A$ since $I=(Kf,g_1,\ldots,g_h)$ by the same surjection.

The constant term of $f_t$ in $x,y$ is a unit times $t^h$ by minimality. Thus $J_t$ and $K$ become comaximal over $\C((t))$ and $I_t=J_t\cap K$ there. This gives the required disjoint union. The coordinates generate the two finite families over $\C[[t]]$ by Nakayama's lemma, so they are families in the affine plane. Take the product of these constructions at the support points, leaving unchanged any factor where $f$ is zero or invertible. The coordinates again generate by reduction at $t=0$.

On the generic fibre all marked slots lie in $D$, since $f_t$ vanishes on the other factor and is a unit on $D$. The $c$ slots assigned to the other factor carry its regular Procesi representation. Factoring the determinant and inducing on the first $n$ slots gives $M^{\rm ind}$ over $\C((t))$. Lift the entries of $Q$ to polynomials in the marked coordinates. The ranks in \eqref{eq:allmatrices} are computed on the ambient free Procesi modules by composing $Q$ with multiplication by the product of the $f_t$ in the marked slots and with $e$. Specialization proves the inequality.

For the last assertion write $U=eM$. Equality for the identity makes the image over $\C[[t]]$ a direct summand with fibre $U$, by elimination at a unit minor. Denote it by $\mathcal U$. From a finite presentation of $U$ over $B_k$, equality for its relation matrix gives
\[
       \dim\Hom_{B_k}(U,U)=\dim\Hom_{B_k}(U,eM^{\rm ind}).
\]
Indeed each Hom space is the kernel of that matrix on copies of the target. Consequently the identity of $U$ lifts to a $B_k$-linear map $U[[t]]\to\mathcal U$, again by constant rank. Average over $S_k$, and also over $S_n$ for $e=1$. The reduction is still the identity so the lift is invertible. An isomorphism over $\C((t))$ descends here to $\C$, since the linear space of intertwiners is defined over $\C$ and its determinant polynomial is nonzero.
\end{proof}

\subsection{A character bound and reduction to one support point}

\begin{proposition}\label{prop:plane}
For every finite planar quotient $A$ and $f\in A$, the $S_n\times S_k$-module $zP_N(A)$ embeds in $\binom sk$ copies of the regular representation. In particular its rank is at most $n!(s)_k$, with equality if and only if the two characters agree.

Write $A=\prod_p A_p$ for its decomposition over the support. Put $N_p=\dim A_p$, $s_p=\dim fA_p$, and let $R_p(j)$ be the rank of multiplication by $f$ in $j$ specified slots of $P_{N_p}(A_p)$. Then
\begin{equation}\label{eq:localsum}
 \frac{\rk(z\,|\,P_N(A))}{n!k!}
  =[u^k]\prod_p\left(\sum_{j=0}^{s_p}
     \frac{R_p(j)}{(N_p-j)!\,j!}\,u^j\right).
\end{equation}
For $k\le s$ equality in the bound holds precisely when every local rank attains its bound for $\max(0,k-s+s_p)\le j\le\min(k,s_p)$.
\end{proposition}

\begin{proof}
For $k>s$ the determinant vanishes. Otherwise use the deformation in Theorem~\ref{thm:fixedD}. The rank on each joint isotypic space can only drop on specialization. The generic fibre is induced from $P_s(D)$ restricted to $S_r\times S_k$, which is $\binom sk$ copies of its regular representation. Induction gives the bound. For the character alone one can also move the nested pair of lengths $N-s,N$ to distinct points by irreducibility \cite[Theorem~3.8]{GRS}, lifting a generator of the kernel on the open set where it continues to generate.

For \eqref{eq:localsum}, split the slot algebra by the support idempotents. The determinant functional is zero unless precisely $N_p$ slots have support $p$ for every $p$. On each surviving summand the determinant factors up to sign, hence the quotient by the radical is the tensor product of the local Procesi algebras. If $j_p$ of the last $k$ slots have support $p$, the number of assignments is
\[
 \frac{n!}{\prod_p(N_p-j_p)!}\,\frac{k!}{\prod_p j_p!}.
\]
Each contributes $\prod_p R_p(j_p)$. This proves the product formula. The local coefficient bounds are $\binom{s_p}j$, whose product series is $(1+u)^s$. A strict loss in any coefficient that can occur in a term of degree $k$ causes a strict loss in that degree, giving the stated criterion.
\end{proof}

\subsection{Every hook for any number of holes}\label{ss:hooks}
We now compute all hook multiplicities simultaneously. For an $S_n$-module $M$ set
\[
 E_j^n(M)=\Hom_{S_j\times S_{n-j}}(\sgn\boxtimes\mathbf1,M)
 \qquad(0\le j\le n),
\]
and use zero outside this range. Put $E_0^0(M)=M$. For $n>0$ let
\[
 \mathcal H_n(M;u)=\sum_{j=0}^{n-1}u^j
            \Hom_{S_n}(S^{(n-j,1^j)},M)
\]
in the character ring of the remaining actions. Pieri gives
$\sum_j u^j E_j^n(M)=(1+u)\mathcal H_n(M;u)$.

\begin{theorem}\label{thm:allholes}
Let $N=n+k$, $0\le k\le s$, $J=fA$, $D=A/\Ann(f)$, $s=\dim D$, $C=A/J$, $r=s-k$ and $z=\prod_{i=1}^k f_{n+i}$. Put $M=P_N(A)/\Ann(z)$. There are isomorphisms
\begin{equation}\label{eq:exteriorholes}
 E_j^n(M)\cong
 \bigoplus_{l+h=j}\bw^l C\otimes E_h^r(P_s(D)).
\end{equation}
They respect $S_k$ and multiplication in every marked slot, acting through $D$ on the right. For a torus action with $f$ of weight $w$, multiply summand $(l,h)$ by $w^h$ in the character formula. For the image $zP_N(A)$ there is an additional overall factor $w^k$.

In particular for $n>0$ and $0\le j<n$,
\begin{equation}\label{eq:hookrank}
 \Hom_{S_n}(S^{(n-j,1^j)},zP_N(A))
 \ \cong\ \C[S_k]^{\oplus\binom sk\binom{n-1}j}
\end{equation}
as ungraded $S_k$-modules. In Question~\ref{q:several} every hook has its conjectured multiplicity, for every shape and every $k$.
\end{theorem}

\begin{proof}
The point of using the mixed spaces $E_j^n$ is that the symmetric slots can be emptied on opposite sides of the determinant. The pairing $\lambda_A(z\,ab)$ defining $M$ is perfect between the projected spaces with alternating first $j$ and alternating last $n-j$ unmarked slots respectively. Indeed the sign adjoint exchanges the two projectors. On the first side the symmetric $n-j$ slots may be filled with units. Average a lift in those slots. Symmetric tensors there are generated by the sums of insertions of single elements of $A$, by expanding products and subtracting terms with coincident slots. The trace identity \eqref{eq:trace} moves each such sum to the other slots plus a scalar. These operations commute with alternation. The opposite side likewise needs only units in its first $j$ slots.

Thus, up to a nonzero scalar, the full projected pairing is
\[
 (\alpha\otimes a,\beta\otimes b)\longmapsto
       \alpha\wedge\beta\wedge fa_1b_1\wedge\cdots\wedge fa_kb_k ,
\]
where $\alpha\in\bw^j A$, $\beta\in\bw^{n-j}A$, and $a,b$ are marked tensors over $D$. Choose a vector-space splitting $A=C\oplus J$, equivariantly in the graded case. For a summand with $l$ entries of $C$ on the left, only $\dim C-l$ such entries can pair on the right. They pair by the perfect exterior pairing of $C$. All other entries lie in $J$. Identify $J$ with $D$ by $d\mapsto fd$. The remaining pairing is
\[
 (\xi\otimes a,\eta\otimes b)\longmapsto
       \xi\wedge\eta\wedge a_1b_1\wedge\cdots\wedge a_kb_k
                 \quad\text{in }\det D,
 \qquad \xi\in\bw^hD,\quad\eta\in\bw^{r-h}D .
\]
This is precisely the same mixed pairing on $P_s(D)$, with no multiplication by $f$ required. Taking left quotients by the radicals proves \eqref{eq:exteriorholes}. Only the $h$ unmarked entries in $J$ shift the grading on the left. The maps leave the marked entries unchanged, proving the assertions on actions.

Since $P_s(D)$ affords the regular representation, $E_h^r(P_s(D))$ consists of $\binom sk\binom rh$ regular $S_k$-modules. Vandermonde convolution, using $\dim C=n-r$, gives $\binom sk\binom nj$ copies in \eqref{eq:exteriorholes}. Divide the generating polynomial by $1+u$ and take marked invariants.
\end{proof}

\begin{corollary}\label{cor:allholes}
Let $\delta$ be the translated shadow of $(i,j)$ in $\mu$, $w=t^iq^j$, and $w_c=t^{c_1}q^{c_2}$. Assume the shadow is proper. For the bigraded derivative spaces in Question~\ref{q:several} one has
\begin{equation}\label{eq:allholes}
 (1+u)\sum_{k=0}^s v^k\mathcal H_{N-k}(M^k_{ij};u)
 =\prod_{c\ \mathrm{outside\ the\ shadow}}(1+uw_c)\,
      \Ht_\delta[1+v-\epsilon uw;q,t],
\end{equation}
where $p_m[-\epsilon uw]=(-1)^{m-1}(uw)^m$. For the full shadow the same formula holds through $v^{N-1}$.
\end{corollary}
\begin{proof}
By the Laplace expansion used above, $M^k_{ij}$ has the graded character of $M^{S_k}$. Indeed the common annihilator in the first $n$ slots is the kernel of the map to that quotient, which is surjective by the trace identity. Graded duality with the derivative span matches equal bidegrees. The grading is the one \emph{before} multiplication by $z$. The coefficient of $(uw)^hv^k$ in the Macdonald evaluation is the Hall pairing with $e_h h_{s-k-h} h_k$, by the alphabet sum rule. These are precisely the marked invariants on the right of \eqref{eq:exteriorholes}. The other factor records exterior powers of $C$.
\end{proof}

For example, for the trivial character set $u=0$. The coefficient of $v^k$ becomes $\langle\Ht_\delta,h_{s-k}h_k\rangle$ and depends only on the translated shadow. The outside cells enter for the first time at the standard representation. At $q=t=1$ the right side of \eqref{eq:allholes} becomes $(1+u)^{N-s}(1+u+v)^s$, displaying the hook multiplicities for all $k$ at once.

The proof also gives an ungraded comparison with one module independent of $A$ outside the shadow. In every hook multiplicity space the marked actions on $M$ agree with those on $\operatorname{Ind}_{S_r}^{S_n}P_s(D)$. Indeed the exterior powers of the $n$-letter permutation representation restrict to sums of exterior powers of the $r$-letter permutation representation with the factors $\bw^l\C^{n-r}$. Frobenius reciprocity gives \eqref{eq:exteriorholes} for that induction. Cancellation of the preceding hook at each step is valid by Krull--Schmidt for modules over $D^{\otimes k}\rtimes S_k$. We next allow one further slot to vary.

\subsection{One box outside the first row and column}\label{ss:interior}

\begin{theorem}\label{thm:interior}
In the notation of Theorem~\ref{thm:allholes}, for $n>0$ and every $\lambda\vdash n$ with
$n+1-\lambda_1-\lambda'_1\le1$,
\[
 \Hom_{S_n}(S^\lambda,zP_N(A))
   \cong \Hom_{S_n}(S^\lambda,M^{\rm ind})
     \quad\text{over }B_k\rtimes S_k.
\]
This gives $\binom sk\dim S^\lambda$ regular $S_k$-modules. In particular the multiplicity of $S^{(a,2,1^b)}$ in $M^k_{ij}$ is
$\binom sk\dim S^{(a,2,1^b)}$ for all $a\ge2$, $b\ge0$, $n=a+b+2$.
\end{theorem}

There is now one more multiplication in the determinant. Its component in $C$ and its component in $J$ act on overlapping spaces. We first compute the pairing that remains after taking the two kernels of the multiplication in $C$.

Put $c=\dim C$. For $0\le l\le c$ let $K_l\subset A\otimes\bw^l C$ be the left kernel of
\begin{equation}\label{eq:horizontal}
 (u\otimes\alpha,v\otimes\beta)\longmapsto
          \overline{uv}\wedge\alpha\wedge\beta\in\det C,
 \qquad \deg\beta=c-1-l ,
\end{equation}
where a bar denotes reduction to $C$. An exterior power of negative degree is zero. On $K_l\times K_{c-l}$ put
\[
 B_l\Bigl(\sum_i u_i\otimes\alpha_i,\sum_j v_j\otimes\beta_j\Bigr)
         =\sum_{i,j}u_iv_j\otimes(\alpha_i\wedge\beta_j).
\]

\begin{lemma}\label{lem:residual}
The values of $B_l$ lie in $J\otimes\det C$. Identify $J$ with $D$ by $fd\leftrightarrow d$ and trivialize $\det C$. At every maximal ideal of $D$ the matrix of $B_l$ has rank $\binom cl$ over the residue field.
\end{lemma}
\begin{proof}
For every $v\in A$ we have $\sum_i\overline{u_iv}\wedge\alpha_i=0$. Contract this identity for $v=v_j$ by an arbitrary linear form on $C$, wedge with $\beta_j$ and sum over $j$. The terms contracting $\alpha_i$ vanish by $\sum_j\overline{u_iv_j}\wedge\beta_j=0$ for each $i$. The other terms say precisely that $B_l$ vanishes on reduction to $C$.

Fix a maximal ideal $\mathfrak p$ of $D$ and form $A_0=A/f\mathfrak p$, with the denominator read in $J$. The algebra $A_0$ has length $c+1$ and the quotient map $A_0\to C$ has one-dimensional kernel. The kernels in \eqref{eq:horizontal} map onto the corresponding kernels for $A_0$, since that form factors through $C$. Thus we need only compute the pairing for $A_0$.

Choose a vector space splitting $A_0=C\oplus\C e$ with $e$ in the kernel. In $P_{c+1}(A_0)$ alternate $l$ slots, symmetrize $c-l$ and leave one slot free. The pairing with the opposite projectors has rank $(c+1)\binom cl$ by regularity. As in Theorem~\ref{thm:allholes} its form is $uv\wedge\alpha\wedge\beta$, with wedges now taken in $A_0$. Splitting the two wedges according to the presence of $e$ gives the matrix
\[
 \begin{array}{c|cc}
      &\text{without }e&\text{with }e\\ \hline
  \text{without }e&B&H_l\\
  \text{with }e&H_{c-l}^{\mathsf t}&0
 \end{array}
\]
up to signs, where $H_i$ is \eqref{eq:horizontal} and $B$ takes the $e$-coefficient of $uv$. For $c>0$ the ranks of the off-diagonal blocks are $c\binom{c-1}l$ and $c\binom{c-1}{l-1}$ by the same calculation in $P_c(C)$, with an out-of-range binomial coefficient read as zero. Both are zero for $c=0$. After eliminating their nonsingular minors the remaining form is $B$ on $K_l\times K_{c-l}$, precisely the reduction of $B_l$. Subtracting the two ranks gives $\binom cl$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:interior}]
For $c=0$ we have $D=A$ and the comparison is the identity. The case $r=0$ follows from regularity and \eqref{eq:split}. Suppose $c,r>0$. Alternate $b$ of the unmarked slots, symmetrize $a=n-1-b$ and leave one free. After emptying the symmetric slots on opposite sides as before, the pairing is
\[
 (u,\alpha,p),(v,\beta,q)\longmapsto
   uv\wedge\alpha\wedge\beta\wedge
       fp_1q_1\wedge\cdots\wedge fp_kq_k ,
 \qquad \alpha\in\bw^b A,\quad\beta\in\bw^a A .
\]
Here $p,q$ are marked tensors over $D$. Split $A=C\oplus J$ as vector spaces. Index the rows by the number $l$ of $C$ entries of $\alpha$, the columns by $l'=c-\#\{C\text{ entries of }\beta\}$. Only $l'=l+1$ and $l'=l$ occur.

The block at $(l,l+1)$ is \eqref{eq:horizontal} tensored with the mixed pairing of Theorem~\ref{thm:allholes} on $P_s(D)$ with $b-l$ alternating slots among $r$. Its rank is
\[
                c\binom{c-1}l\binom r{b-l}(s)_k .
\]
In the block at $(l,l)$ restrict the first factors to $K_l$ and $K_{c-l}$. The multiplication in the free slot then gives $B_l$, independently of the chosen splitting. Over $D$ we may take linear combinations of the rows and columns of $B_l$, since a coefficient in $D$ acts by any lift in $A$ on the free slot, which preserves the kernels. By Lemma~\ref{lem:residual} we can obtain an identity matrix of size $\binom cl$ this way. Indeed choose lifts of invertible minors separately on each local factor, combine them by the idempotents and invert the resulting matrix. Thus the restricted block contains $\binom cl$ copies of the pairing on $P_s(D)$ with one free slot and $b-l$ alternating slots among the other $r-1$. Their total rank is
\[
                r\binom cl\binom{r-1}{b-l}(s)_k .
\]

These ranks add as a lower bound. In each row group put the rows for a nonsingular minor of the restricted block first, then those for the block at $(l,l+1)$. In each column group put the columns for $(l-1,l)$ first, then those for the restricted block. In order of increasing indices this gives a block lower triangular minor. Indeed the restricted rows kill the next column group and the restricted columns kill the preceding row group. Summing the two displayed ranks gives
\[
                   (c+r)\binom{n-1}b(s)_k .
\]
The same minor proves the assertion with the marked actions. Denote by $E^h_i$ the mixed projection on $h$ slots as before, and by $F^h_i$ the projection with $i$ alternating slots, $h-1-i$ symmetric slots and one free. Use zero for indices outside these ranges. Apply a rectangular matrix $Q$ over $B_k$ to the marked arguments on the left of the pairing, with the corresponding number of copies on the right. All eliminations above leave those arguments untouched. Thus the triangular minor gives the lower bound
\begin{align*}
 \rk(Q\mid F^n_b(M))\ \ge\
 &\sum_l c\binom{c-1}l\,\rk(Q\mid E^r_{b-l}(P_s(D)))\\
 &+\sum_l\binom cl\,\rk(Q\mid F^r_{b-l}(P_s(D))).
\end{align*}
Indeed one chooses the nonsingular minors of the diagonal pairings after applying $Q$. The right side is the rank on $F^n_b(M^{\rm ind})$. In the induced representation the free slot either carries one of the $c$ outside labels, with $l$ of the other $c-1$ labels in the alternating group, or lies in the $r$ slots, with $l$ of the $c$ outside labels in the alternating group. Each choice gives the indicated projection by restriction to the stabilizer. Theorem~\ref{thm:fixedD} gives equality.

The same equality holds on every irreducible multiplicity space detected by these projections. In fact all rank deficits are nonnegative by \eqref{eq:allmatrices} for primitive idempotents, and each mixed deficit is their sum with the corresponding multiplicities. The two projectors on $n-1$ slots together detect the hooks as $b$ varies, by Pieri. Branching gives precisely the partitions of $n$ in the theorem. Apply Theorem~\ref{thm:fixedD} once more, then take $S_k$-invariants.
\end{proof}

\subsection{Leaving one or two cells in the shadow}\label{ss:leave}

It is also possible to work from the other end of the shadow. The number of positions remaining in it can be much smaller than the number of holes. We use the algebra $D$ of the entire shadow to control those remaining positions.

\begin{theorem}\label{thm:leave}
If $s-k\in\{1,2\}$, Question~\ref{q:general} has an affirmative answer for every planar quotient $A$ and every $f$. In particular, for every monomial shadow and $s-k\in\{1,2\}$,
\[
 \rk(z\,|\,P_N(I_\mu))=n!k!\binom sk,\qquad
 M^k_{ij}\cong\C[S_n]^{\oplus\binom sk}.
\]
Together with the one-hole theorem and Theorem~\ref{thm:multi}, this proves Bergeron's formula for every number of holes in every shadow of size at most four.
\end{theorem}

\begin{proof}
Set $r=s-k$, $J=fA\cong D$ as an $A$-module and $C=A/J$, of dimension $n-r$. For $u\in A^{\otimes n}$ take the exterior product of the $n$ entries and project
\begin{equation}\label{eq:project}
 \bw^n A\longrightarrow\det C\otimes\bw^r J
                    \cong\bw^r D,
 \qquad u\longmapsto \psi(u),
\end{equation}
trivializing $\det C$. This is canonical up to the trivialization. Every wedge has at least $r$ entries in $J$ after choosing lifts of a basis of $C$, and we discard terms with more. Send $d_1\wedge\cdots\wedge d_r$ to the alternating sum of their placements in the first $r$ slots of $T=P_s(D)$. Denote the resulting map by $\Psi$. Write $\Lambda$ for the determinant functional of $T$.

Let $H=T^{S_r}$ and $V=T^{\sgn_{S_r}}$, for the first $r$ slots only. The perfect multiplication pairing on $T$ restricts to a perfect pairing of $H$ with $V$, both of dimension $s!/r!$. The last $k$ slots generate $H$ as an algebra. Indeed, average a polynomial lift in the first $r$ slots, then eliminate their polarized power sums by \eqref{eq:trace}. The rank sought is the rank of the scalar form on $A^{\otimes n}\otimes H$
\begin{equation}\label{eq:join}
 (u\otimes h,v\otimes h')\longmapsto
                   \Lambda\bigl(hh'\Psi(uv)\bigr).
\end{equation}
In fact, the projection of the original last $k$ slots to $H$ is surjective, and Laplace expansion of $\lambda_A(z\,\cdot)$ along these columns gives \eqref{eq:join} up to the nonzero factor $1/r!$ and an orientation sign. The form on the slot algebra has rank equal to that of multiplication by $z$, by the perfect pairing defining $P_N(A)$.

\smallskip\noindent\emph{One remaining cell.}
Here $H=V=T$. The first slot of $T$ makes it a $D$-algebra. Over $D$ define
\[
 A_1=(D\otimes A)/\ker\bigl(D\otimes J\longrightarrow D\bigr),
       \qquad d\otimes fa\longmapsto d\bar a .
\]
The kernel is an ideal and the quotient is free of rank $n$ over $D$, since $A_1$ is an extension of $D\otimes C$ by a single free summand. The determinant in $A_1$ on the original slots is precisely $\psi$, now valued in $D$. Thus \eqref{eq:join} factors through a surjection onto $T\otimes_D P_n(A_1)$. Its pairing is the perfect $T$-valued determinant pairing followed by $\Lambda$, hence perfect over $\C$. Its dimension is $n!s!$, as asserted.

\smallskip\noindent\emph{Two remaining cells.}
By Proposition~\ref{prop:plane} we may first assume that $A$ is local. Translate the support of $D$ to the origin. If $D$ is curvilinear use Theorem~\ref{thm:multi}. Otherwise $D/\fm_D^2=\C[x,y]/(x,y)^2$. The algebra $H$ is local, as $T$ is a quotient of the tensor power of a local algebra with residue field $\C$. Denote its maximal ideal by $\mathfrak a$. As an $H$-module $V$ is generated by $x_2-x_1,y_2-y_1$. Indeed an alternating polynomial in the first two slots is odd in the two differences and hence is a sum of these differences times invariant polynomials. Modulo $\mathfrak a V$, the image of $d\wedge e$ is therefore given by
\[
   d(0)\operatorname{lin}(e)-e(0)\operatorname{lin}(d)
\]
in the two generators, where $\operatorname{lin}$ denotes the linear term. This assertion only requires a surjection from the space of linear forms to $V/\mathfrak a V$.

To see the resulting linear pencil of pairings, put $A_*=A/(f\fm_D^2)$, using the identification of $D$ with $J$. This algebra has dimension $n+1$. The vectors $fx,fy$ in $A_*$ span a two-dimensional socle subspace. The line of quotients
\[
 A_{a,b}=A_*/\C f(bx-ay),\qquad [a:b]\in\PP^1,
\]
parametrizes keeping the direction $x\mapsto at,\ y\mapsto bt$ in $\C[t]/(t^2)$. The determinants on these quotients are precisely the linear forms above evaluated at $(a,b)$, by \eqref{eq:project}. Their pairing on the restriction $E$ of the rank $n!$ Procesi bundle takes values in $\OO(1)$.

We need all sections on this line. By Corollary~\ref{cor:splitting} the restriction is a sum of exterior powers of the quotient bundle of the socle. On our line that quotient is a direct sum of trivial bundles and one $\OO(1)$. Hence
\[
 E=\OO^{\,a_0}\oplus\OO(1)^{\,a_0},\qquad a_0=n!/2 ,
\]
where equality of the two ranks follows by perfect duality into $\OO(1)$. The positive summand pairs to zero with itself and pairs perfectly with the trivial summand. Moreover $A^{\otimes n}$ maps onto $H^0(E)$. Indeed constant exterior tensors on the socle generate all sections of each exterior power on this line, since the two varying basis vectors give both sections of $\OO(1)$. They lift to the completed family by the splitting and the tautological quotient map. By Proposition~\ref{prop:sections} and \eqref{eq:Raction} these sections come from the fibre $P_{n+1}(A_*)$, and the last slot can be eliminated by \eqref{eq:trace}. This proves the required surjectivity.

Choose tuples $U$ of $a_0$ elements and $W$ of $2a_0$ elements lifting bases of the two spaces of sections. Write the $V$-valued matrix of $\Psi(uv)$ on these elements as
\[
 \begin{pmatrix}X&Y\\Y^{\mathsf t}&Z\end{pmatrix}.
\]
The entries of $Z$ belong to $\mathfrak a V$. The map $Y:H^{2a_0}\to V^{a_0}$ is surjective by Nakayama's lemma. Indeed modulo $\mathfrak a V$ it is the perfect cross pairing on the line with the two sections of $\OO(1)$ mapped to the two generators of $V/\mathfrak a V$.

We can make $X$ zero. Replace $U$ by $U+WL$ with $YL=-X/2$. The new upper left block is $L^{\mathsf t}ZL$ and the cross pairing remains surjective modulo $\mathfrak a$. Whenever the current $X$ lies in $\mathfrak a^jV$ we may take $L$ with entries in $\mathfrak a^j$, so the next block lies in $\mathfrak a^{2j+1}V$. Nilpotence finishes the process. Now the first $a_0$ copies of $H$ are isotropic for \eqref{eq:join} and pair with full rank against the other copies. Thus the scalar rank is at least $2a_0\dim H=n!s!/2$.

Proposition~\ref{prop:plane} gives the reverse inequality. For arbitrary support, every term in \eqref{eq:localsum} has $0\le s_p-j_p\le2$ at each point. The cases of zero and one follow from Theorem~\ref{thm:multi} and the first part of the proof. The local argument just given covers two. Thus the bound is attained at every support point and the character assertion follows by taking $S_k$-invariants.
\end{proof}

\subsection{Every number of holes in shadows of shape $(a,1)$}

The pencil in the preceding proof also handles arbitrarily many remaining cells. Its two directions now come from different exterior powers of the same chain of powers of a linear form.

\begin{theorem}\label{thm:stretch}
If $D$ is local of Hilbert function $(1,2,1,\ldots,1)$, then
\[
             \rk(z\,|\,P_N(A))=n!(s)_k
\]
for every $k$. Consequently Bergeron's several-hole formula holds for all labels and every number of holes whenever the translated shadow is $(a,1)$ or its transpose.
\end{theorem}
\begin{proof}
We may assume that $A$ is local by Proposition~\ref{prop:plane}. Indeed, at any other support point $f$ vanishes in the local algebra. We can also assume $3\le r=s-k\le s-2$ by the results above. Choose $x$ with $x^{s-2}\ne0$ in $D$, possible by polarization. The powers $x^2,\ldots,x^{s-2}$ form a basis of $\fm_D^2$. Complete $x$ to generators $x,y$ and subtract a polynomial in $x$ from $y$ to achieve $xy=0$. Then $y^2\in\C x^{s-2}$ since $xy^2=0$.

Use $H,V,\mathfrak a$ from the proof of Theorem~\ref{thm:leave}. The map $\bw^rD\to V/\mathfrak a V$ is onto, since the last $k$ slots generate $H$ and alternation in the first $r$ slots spans $V$ over $H$. In the basis $1,x,\ldots,x^{s-2},y$ only two wedges can have nonzero image:
\[
    1\wedge x\wedge\cdots\wedge x^{r-2}\wedge x^{r-1},
    \qquad
    1\wedge x\wedge\cdots\wedge x^{r-2}\wedge y .
\]
Indeed an alternant of powers of $x$ is the Vandermonde times a Schur polynomial. If the exponents are not consecutive starting at zero, the symmetric factor has positive degree and belongs to $\mathfrak a$. For an alternant with $y$ in one column, expand along this column. In each term the symmetric factor in the other $r-1$ places is the same Schur polynomial evaluated on all $r$ places after multiplication by $y_i$ in the omitted place $i$, because $x_i y_i=0$. This factor again kills the image unless the powers start at zero and are consecutive.

Now $A_*=A/(fx^rD)$ has dimension $n+1$. The classes of $fx^{r-1},fy$ span a socle plane, since $r\le s-2$. Modulo $\mathfrak a V$ the matrix in \eqref{eq:join} is therefore the image of the determinant pencil for
\[
            A_*/\C f(bx^{r-1}-ay),\qquad [a:b]\in\PP^1.
\]
Indeed the two coefficients in the exterior projection \eqref{eq:project} are precisely those of the two surviving wedges. The splitting and section argument in Theorem~\ref{thm:leave} applies to any socle plane. It gives $n!/2$ trivial sections paired with the two sections of each of $n!/2$ positive summands. The cross block thus surjects onto $(V/\mathfrak a V)^{n!/2}$ even if the two wedge classes are dependent. Lifting over $H$ and eliminating the upper left block as there gives scalar rank at least $n!\dim H=n!s!/r!$. Proposition~\ref{prop:plane} gives equality. Taking marked invariants proves the assertion for diagrams.
\end{proof}

\begin{corollary}\label{cor:allmarks}
The rank in Question~\ref{q:general} equals $n!(s)_k$ for all $k$ if at each point $p$ at least one of the following holds. The element $f$ is a unit in $A_p$, the local image algebra $D_p$ is curvilinear or has Hilbert function $(1,2,1,\ldots,1)$, $s_p\le4$, or $s_p=5$ and $D_p$ is Gorenstein.
\end{corollary}
\begin{proof}
In \eqref{eq:localsum} a unit gives the full local rank. Apply Theorems~\ref{thm:multi} and~\ref{thm:stretch} to the two families of local algebras. For $s_p\le4$ every positive $j\le s_p$ either equals one or leaves at most two points. For $s_p=5$ only $j=2$ remains, and Theorem~\ref{thm:multi}\textup{(ii)} applies.
\end{proof}

\subsection{Induction with all marked coordinates}

\begin{theorem}\label{thm:fullind}
Suppose $k=1$, $r\le2$, $D$ is curvilinear, or $k=2$ and $D$ is Gorenstein. Then
\begin{equation}\label{eq:fullind}
           P_{n+k}(A)/\Ann(z)\ \cong\
                    \operatorname{Ind}_{S_r}^{S_n}P_s(D)
\end{equation}
over $\C[S_n]\otimes(B_k\rtimes S_k)$. Thus the same isomorphism works for all systems of equations in the marked coordinates, including their kernels and images.
\end{theorem}

\begin{proof}
The claim for $s=k=0$ is regularity. First work at one point with $s>0$. It suffices by Theorem~\ref{thm:fixedD} to identify the underlying $B_k$-module. The cases of an invertible $f$, $k=0$, $k=1$ and $r=0$ follow from regularity, Theorem~\ref{thm:induced} and \eqref{eq:split}.

Use the algebra $H$ and its dual $V$ of \eqref{eq:join}. For $r=1$ the free module in the proof of Theorem~\ref{thm:leave} gives $H^{n!}$, as required. If $D$ is curvilinear, $P_s(D)$ is the ordinary coinvariant ring in a parameter of $D$ by the determinant pairing. It is free of rank $r!$ over $H$ by the ordinary coinvariant basis in the first $r$ variables. The alternating part $V$ is a free $H$-module of rank one generated by their Vandermonde, by taking the alternating summand before quotienting by symmetric functions. A wedge of the first $r$ powers starting at $1$ maps to this generator. Thus modulo the maximal ideal of $H$ the determinant in \eqref{eq:join}, in this basis, is the determinant of the length-$n$ quotient of $A$ by $f\mathfrak m_D^r$. Indeed any other increasing list of exponents has a symmetric factor of positive degree. The matrix over $H$ therefore has a unit minor of size $n!$ by regularity on this quotient. Its image contains $H^{n!}$ and the dimension bound gives equality.

For $r=2$ the elimination in the proof of Theorem~\ref{thm:leave} gives a short exact sequence
\[
                          0\longrightarrow H^{n!/2}\longrightarrow M\longrightarrow V^{n!/2}\longrightarrow0.
\]
Indeed the corrected isotropic rows give an injection of $H^{n!/2}$ into the quotient by the radical. Pairing against them maps the quotient onto $V^{n!/2}$, with precisely those rows as kernel by dimension. For each matrix $Q$ the rank on this extension is at least the sum of the ranks on its two ends, by restriction and projection. Since $P_s(D)=H\oplus V$ by the two characters of $S_2$, that sum is the rank on $M^{\rm ind}$. Theorem~\ref{thm:fixedD} gives the opposite inequality and the isomorphism.

For two marks and Gorenstein $D$ we need the relative form of Theorem~\ref{thm:induced}. Under the hypotheses of Lemma~\ref{lem:relative}, its isomorphism holds over the local Artin base, with the ranks read on the closed fibre. Indeed that lemma identifies the image summands with the modules $N_{m-p}$ for the restricted dual presentation over the base. If the closed dual needs $d$ generators, lift a minimal list and append zeros. Nakayama's lemma gives a generating list, and the invertible change of list and \eqref{eq:stabilize} work over the base. Thus the coefficient of $N_{d-q}$ is again $U_{n,d,q}$ by the same binomial identity. Comparison with the disjoint product of the image algebra and constant reduced points proves the relative isomorphism.

Apply Lemma~\ref{lem:remove} both to $(A,f)$ and to $(D,1)$. After the last mark the image algebra for the next mark in the two constructions is the same algebra over $D$,
\[
            D'=(D\otimes D)/D\Bigl(\sum_i u_i\otimes v_i\Bigr).
\]
Indeed the injection by $f$ identifies the line removed from $D\otimes fA$ with this diagonal line. The relative one-mark isomorphism therefore gives $M\simeq\operatorname{Ind}_{S_{s-2}}^{S_n}P_{s-1}(D')$ over both marked coordinates. The second removal construction identifies $P_{s-1}(D')$ with $P_s(D)$, keeping the last two coordinate actions. Theorem~\ref{thm:fixedD} restores the transposition of the marks.

For several support points, decompose according to the support of each marked slot as in \eqref{eq:localsum}. At a fixed assignment with $j_p$ marks at $p$ the unmarked representation is induced from $\prod_p S_{N_p-j_p}$ on the tensor product of the local modules. Applying the local descriptions and transitivity of induction leaves induction from $\prod_p S_{s_p-j_p}$ on the local Procesi fibres. This is the same decomposition for $M^{\rm ind}$, with the marked coordinates unchanged. Under each stated hypothesis every local comparison applies, since $s_p-j_p\le r$ and $j_p\le k$. Again Theorem~\ref{thm:fixedD} gives the full action.
\end{proof}

\subsection{Computer checks}
The accompanying programs compute spaces of derivatives by linear algebra modulo the prime $2^{31}-1$ and compare them with the statements above. The following cases were checked.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item The dimension $k\,n!$ and the regular character in Theorem~\ref{thm:A}(i) for all $239$ pairs of a partition $\mu$ with $2\le|\mu|\le7$ and a cell of $\mu$, and the bigraded formula in Theorem~\ref{thm:A}(ii) for the $134$ pairs with $|\mu|\le6$.
\item Theorem~\ref{thm:B}(i) for $143$ ideals and polynomials with $n+1\le6$, including $68$ cases in which $I$ is not monomial.
\item Theorem~\ref{thm:C} and Theorem~\ref{thm:D} for all $\mu$ with $|\mu|\le6$ and all cells, and Lemma~\ref{lem:uniform} for $|\mu|\le10$.
\item Theorem~\ref{thm:dimension}, Corollary~\ref{cor:basis} and Theorem~\ref{thm:rank} for all monomial ideals of colength at most $11$ and all $r$.
\item The dimension $46$ in Theorem~\ref{thm:E}, over $\Q$.
\item Question~\ref{q:several} for all $\mu$ with $|\mu|\le6$ and all $k$, and Question~\ref{q:general} for all monomial ideals of colength at most $6$, all $k$, all monomials $f$ and several random polynomials $f$. No counterexample was found.
\item The criterion in Theorem~\ref{thm:union} and the evaluation of \eqref{eq:allunions} at $(t,q)=(3257,1823)$ for all nonempty unions through seven cells. The block test of Theorem~\ref{thm:common} for every partition through twenty cells.
\end{enumerate}

\subsection*{Open question}
With $r=s-k\ge0$, is $P_{n+k}(A)/\Ann(z)$ isomorphic to $\operatorname{Ind}_{S_r}^{S_n}P_s(D)$ as a module over $\C[S_n]\otimes(D^{\otimes k}\rtimes S_k)$, where $S_r$ permutes the unmarked slots of $P_s(D)$? Theorems~\ref{thm:interior} and~\ref{thm:fullind} give cases of this isomorphism. In general it would give the rank formula of Question~\ref{q:general} and Bergeron's several-hole conjecture.

\end{document}